\documentclass[11pt]{article}

\usepackage[letterpaper,left=1.12in,right=1.12in,top=1.00in,bottom=1.05in]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{microtype}
\usepackage{enumitem}
\usepackage[hidelinks]{hyperref}
\usepackage{cite}

\hypersetup{
	colorlinks=true,
	linkcolor=blue,
	filecolor=blue,
	urlcolor=blue,
	citecolor=cyan,
}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}{Lemma}[section]

\newtheorem{claim}{Claim}[section]

\newtheorem{conjecture}{Conjecture}[section]
\newtheorem{corollary}{Corollary}[section]

\allowdisplaybreaks
\numberwithin{equation}{section}

\ifdefined\pdfgentounicode
  \input{glyphtounicode}
  \IfFileExists{glyphtounicode-cmr.tex}{\input{glyphtounicode-cmr}}{}
\fi

\newcommand{\E}{\mathbb E}
\newcommand{\Var}{\operatorname{Var}}
\newcommand{\ind}{\mathbf 1}
\newcommand{\ST}{\mathcal S_T}
\makeatletter
\renewcommand{\@fnsymbol}[1]{\ensuremath{\ifcase#1\or *\or \dagger\else \ddagger\fi}}
\makeatother

\begin{document}

\title{Ore-degree conditions for matchings in uniform hypergraphs}

\author{Xiaona Fang\footnote{Email: xiaonafang@smail.nju.edu.cn}, Jiabao Yang\footnote{Email: jbyang1215@nju.edu.cn}\\
\small{School of Mathematics, Nanjing University, Nanjing 210093, P.R. China}}

\date{}

\maketitle

\vspace{1.1em}
\begin{abstract}
For a noncomplete $r$-uniform hypergraph $\mathcal H$ on $n$ vertices, let $\sigma_r(\mathcal H)$ denote the minimum of $\sum_{v\in F}d_{\mathcal H}(v)$ over all non-edges $F$ of $\mathcal H$.
Balogh, Palmer, and Raeisi \cite{BaloghPalmerRaeisi2026} conjectured that if $r\ge 2$, $s\ge 2$, and $n>2rs$, then every such $\mathcal H$ satisfying
\[
 \sigma_r(\mathcal H)>r\left(\binom{n-1}{r-1}-\binom{n-s}{r-1}\right)
\]
contains a matching of size $s$.
In this paper, we prove this conjecture for all $r,s\ge 2$ and $n>2rs$.
We also determine all extremal $r$-graphs.
\end{abstract}

\section{Introduction}
For a set $V$ and a positive integer $r$, we denote by $\binom Vr$ the family of all $r$-subsets of $V$.
An \emph{$r$-uniform hypergraph} (or \emph{$r$-graph}) on $V$ is a family $\mathcal H\subseteq\binom Vr$.
We call the members of $\mathcal H$ \emph{edges} and those of $\binom Vr\setminus\mathcal H$ \emph{non-edges}.
For $v\in V$, the \emph{degree} $d_{\mathcal H}(v)$ of $v$ in $\mathcal H$ is the number of edges containing $v$.
The \emph{minimum vertex degree} of $\mathcal H$ is $\delta_1(\mathcal H)=\min_{v\in V}d_{\mathcal H}(v)$.
A \emph{matching} in $\mathcal H$ is a family of pairwise disjoint edges.
It is called \emph{perfect} if it covers $V$.
The \emph{matching number} $\nu(\mathcal H)$ of $\mathcal H$ is the maximum size of a matching in $\mathcal H$.
For convenience, we let $[n]=\{1,2,\cdots,n\}$.

A classical problem in extremal combinatorics is to determine the maximum number of edges in an $n$-vertex $r$-graph with no matching of size $s$.
In 1965, Erd\H os \cite{Erdos1965} made the following conjecture.
\begin{conjecture}[Erd\H os Matching Conjecture {\cite{Erdos1965}}]\label{EMC}
Let $n,r,s$ be integers such that $r\ge2$, $s\ge2$, and $n\ge rs$.
If $\mathcal H$ is an $n$-vertex $r$-graph with $\nu(\mathcal H)<s$, then
\[
 |\mathcal H|\le\max\left\{\binom{rs-1}r,\ \binom nr-\binom{n-s+1}r\right\}.
\]
\end{conjecture}
The two terms in Conjecture~\ref{EMC} arise from the following constructions.
For the first, we take a complete $r$-graph on $rs-1$ vertices and add $n-rs+1$ isolated vertices.
The resulting family has $\binom{rs-1}r$ edges and contains no matching of size $s$.
For the second construction, we fix an $(s-1)$-set $T\subseteq[n]$ and let
\[
 \ST=\left\{F\in\binom{[n]}r\ \middle|\ F\cap T\ne\varnothing\right\}.
\]
Clearly, $|\ST|=\binom nr-\binom{n-s+1}r$.
Moreover, every edge of $\ST$ meets $T$, so $\nu(\ST)\le s-1$.

Conjecture~\ref{EMC} reduces to the Erd\H os--Ko--Rado theorem \cite{ErdosKR1961} when $s=2$ and to the Erd\H os--Gallai theorem on matchings \cite{ErdosGallai1959} when $r=2$.
When $s=3$, Bence-Muk \cite{BenceMuk2026a,BenceMuk2026b} proved the conjecture for $r\in\{4,5,6\}$ and for all sufficiently large $r$.
In the general case, Frankl \cite{Frankl2013} proved that if $n\ge(2s-1)r-s+1$ and $\nu(\mathcal H)<s$, then $|\mathcal H|\le|\ST|$.
For all sufficiently large $s$, Frankl and Kupavskii \cite{FranklKupavskii2022} weakened the assumption on $n$ to $n\ge(5r-2)(s-1)/3$.
For each fixed $r\ge3$ and sufficiently large $s$, Cao, Liu, and Zhang \cite{CaoLiuZhang2026} further relaxed this condition to $n\ge(r+1)(s-1)$ and to $n\ge(r+3/5)(s-1)$ for $r\ge5$.
For each fixed $r\ge3$ and all sufficiently large $s$ depending on $r$, Chi, Sun, and Wang \cite{ChiSunWang2026} proved Conjecture~\ref{EMC} for the full range $n\ge rs$ and determined all extremal families.
Iarovikova et al. \cite{IarovikovaEtAl2026} proved Conjecture~\ref{EMC} for sufficiently large $n$.
They also showed that, except when $s=2$ and $n=2r$, every extremal family in this range is isomorphic to one of the two constructions above.
Wen and Lv \cite{WenLv2026} proved the conjecture and characterized all extremal families for $s$ above an absolute constant and $n\ge rs$.
Ling \cite{Ling2026} proved a rainbow version for all sufficiently large $r+s$.
Taking all $s$ families to be equal yields Conjecture~\ref{EMC} in the same range.
For further results in this direction, we refer the reader to \cite{AlonFrankl2024,DuanNingPengWangYang2020,Wang2020,YangYuan2024,YangZhang2027}.

We now turn to the corresponding degree problem.
For $n\ge rs$, it is natural to ask how large the minimum vertex degree of an $n$-vertex $r$-graph must be to guarantee a matching of size $s$.
The construction above shows that this threshold is at least $\delta_1(\ST)+1$, since $\nu(\ST)<s$.
Indeed, every vertex of $T$ has degree $\binom{n-1}{r-1}$ in $\ST$, while each vertex outside $T$ lies in exactly $\binom{n-s}{r-1}$ non-edges.
Thus we have $\delta_1(\ST)=\binom{n-1}{r-1}-\binom{n-s}{r-1}$.
Bollob\'as, Daykin, and Erd\H os~\cite{BollobasDaykinErdos1976} showed that this bound is best possible for $n>2r^3(s+1)$ by proving that $\delta_1(\mathcal H)>\delta_1(\ST)$ implies $\nu(\mathcal H)\ge s$.
Huang and Zhao~\cite{HuangZhao2017} subsequently relaxed the condition on $n$ to $n\ge 3r^2s$.
For any fixed $r\ge3$ and $\beta>0$, Guo, Lu, and Jiang~\cite{GuoLuJiang2023} proved that $\delta_1(\mathcal H)>\delta_1(\ST)$ implies $\nu(\mathcal H)\ge s$ for $s\le\bigl(r/(2(r-1))-\beta\bigr)n/r$ and sufficiently large $n$.
For further results on degree versions of the Erd\H os Matching Conjecture~\cite{Erdos1965}, see~\cite{ChangGeHanWang2022,KuhnOsthusTownsend2014,LuYuYuan2021}.

For $r=3$ and sufficiently large $n$, K\"uhn, Osthus, and Treglown~\cite{KuhnOsthusTreglown2013} determined the exact minimum vertex degree threshold $\binom{n-1}{2}-\binom{n-s}{2}+1$ for every $1\le s\le n/3$.
In particular, when $n=rs$, a matching of size $s$ is a perfect matching.
For $3$-graphs, H\`an, Person, and Schacht~\cite{HanPersonSchacht2009} obtained an asymptotically sharp minimum vertex degree bound for a perfect matching.
For sufficiently large $n$ divisible by $r$, Khan independently determined the exact threshold for $r=3$~\cite{Khan2013} and later proved the corresponding result for $r=4$~\cite{Khan2016}.
For every fixed $r\ge3$ and sufficiently large $n$ divisible by $r$, a theorem of Han, Lu, Wang, and Yuan~\cite{HanLuWangYuan2026} gives the exact minimum vertex degree threshold for a perfect matching.

In graph theory, a minimum degree condition can often be weakened by considering the degree sum of two nonadjacent vertices.
To illustrate this, let $G$ be a graph of even order $n\ge4$.
By Dirac's theorem~\cite{Dirac1952}, $G$ contains a Hamilton cycle if $\delta_1(G)\ge n/2$.
Ore~\cite{Ore1960} showed that the same conclusion holds under the weaker assumption that $d_G(u)+d_G(v)\ge n$ for every pair of nonadjacent vertices $u,v$.
In either case, taking alternate edges of the Hamilton cycle yields a perfect matching in $G$.

Following Balogh, Palmer, and Raeisi~\cite{BaloghPalmerRaeisi2026}, we define the \emph{Ore-degree} of a noncomplete $r$-graph $\mathcal H$ on $V$ by
\[
 \sigma_r(\mathcal H)=\min\left\{\sum_{v\in F}d_{\mathcal H}(v)\ \middle|\ F\in\binom Vr\setminus\mathcal H\right\}.
\]
Since a complete $r$-graph on $n\ge rs$ vertices contains a matching of size $s$, we need only consider noncomplete $r$-graphs.
The following theorem of Balogh, Palmer, and Raeisi~\cite{BaloghPalmerRaeisi2026} gives a sufficient condition for the existence of a matching of prescribed size.

\begin{theorem}[Balogh, Palmer, and Raeisi~\cite{BaloghPalmerRaeisi2026}]\label{BPRorig}
Let $n,r,s$ be integers such that $r\ge3$, $s\ge2$, and $n\ge3r^2(s-1)$.
If an $n$-vertex $r$-graph $\mathcal H$ satisfies
\[
 \sigma_r(\mathcal H)>r\left(\binom{n-1}{r-1}-\binom{n-s}{r-1}\right),
\]
then $\mathcal H$ contains a matching of size $s$.
\end{theorem}

The family $\ST$ shows that the Ore-degree bound in Theorem~\ref{BPRorig} is sharp.
Indeed, every non-edge of $\ST$ lies in $V\setminus T$ and hence consists of $r$ vertices of minimum degree.
It follows that $\sigma_r(\ST)=r\delta_1(\ST)$, whereas $\nu(\ST)<s$.
Recall that an $r$-graph is \emph{intersecting} if every two edges have a common vertex.
Thus $\mathcal H$ is intersecting if and only if $\nu(\mathcal H)<2$.
For $r\ge3$ and $n\ge2r+2$, Balogh, Palmer, and Raeisi~\cite{BaloghPalmerRaeisi2026} proved that every intersecting $r$-graph $\mathcal H$ on $n$ vertices satisfies $\sigma_r(\mathcal H)\le r\binom{n-2}{r-2}$, with equality only for the family of all $r$-sets containing a fixed vertex.
If, in addition, no vertex belongs to every edge of $\mathcal H$ and $n\ge4r^2$, they obtained the sharp upper bound $r\bigl(\binom{n-2}{r-2}-\binom{n-r-2}{r-2}\bigr)$.

Balogh, Palmer, and Raeisi~\cite{BaloghPalmerRaeisi2026} also proved a rainbow version of Theorem~\ref{BPRorig}.
Let $r\ge3$, $s\ge2$, and $n>3r^2s$, and suppose that $\mathcal H_1,\ldots,\mathcal H_s$ are properly edge-colored $r$-graphs on the same $n$-vertex set with colors from a common set.
If each $\mathcal H_i$ satisfies the Ore-degree condition in Theorem~\ref{BPRorig}, then there are pairwise disjoint edges $E_i\in\mathcal H_i$, $1\le i\le s$, whose colors are pairwise distinct.

Balogh, Palmer, and Raeisi~\cite{BaloghPalmerRaeisi2026} conjectured that the condition on the number of vertices in Theorem~\ref{BPRorig} can be relaxed to $n>2rs$.

\begin{conjecture}[Balogh, Palmer, and Raeisi~\cite{BaloghPalmerRaeisi2026}]\label{BPRconj}
Let $n,r,s$ be integers such that $r\ge2$, $s\ge2$, and $n>2rs$.
If an $n$-vertex $r$-graph $\mathcal H$ satisfies
\[
 \sigma_r(\mathcal H)>r\left(\binom{n-1}{r-1}-\binom{n-s}{r-1}\right),
\]
then $\mathcal H$ contains a matching of size $s$.
\end{conjecture}

For $r=2$, Conjecture~\ref{BPRconj} follows from a result of Omidi and Raeisi~\cite{OmidiRaeisi2024} on matchings in edge-colored graphs.
For each fixed $r\ge3$, Zhang, Cao, and Lu~\cite{ZhangCaoLu2026} proved Conjecture~\ref{BPRconj} for $n\ge3rs$ and sufficiently large $s$.
Guo, Kan, Lu, and Yuan~\cite{GuoKanLuYuan2026} established the conjecture for each fixed $r\ge3$ and sufficiently large $n$.
Furthermore, Wei and Xu~\cite{WeiXu2026} showed that for each $r\ge3$ there is a constant $C(r)$ such that the Ore-degree condition in Conjecture~\ref{BPRconj} suffices for $n\ge rs+C(r)$.
They also settled Conjecture~\ref{BPRconj} for $r=3$ and extended the bound $\sigma_r(\mathcal H)\le r\binom{n-2}{r-2}$ for intersecting $r$-graphs, including the equality case, to $n\ge2r+1$.

In this paper, we prove Conjecture~\ref{BPRconj} and determine all extremal families.
Our main result is as follows.

\begin{theorem}\label{main}
Let $r,s\ge2$ and $n>2rs$ be integers.
If an $r$-graph $\mathcal H$ on a set $V$ of $n$ vertices satisfies $\nu(\mathcal H)<s$, then
\begin{equation}\label{mainineq}
 \sigma_r(\mathcal H)\le r\left(\binom{n-1}{r-1}-\binom{n-s}{r-1}\right).
\end{equation}
Equality holds in \eqref{mainineq} if and only if there exists an $(s-1)$-set $T\subseteq V$ such that
\begin{equation}\label{eq:sharp}
 \ST\setminus\binom Tr\subseteq\mathcal H\subseteq\ST.
\end{equation}
\end{theorem}

Guo, Kan, Lu, and Yuan~\cite{GuoKanLuYuan2026} used the family $\ST\setminus\binom Tr$ to show that the bound is sharp.
Theorem~\ref{main} shows that the extremal $r$-graphs are exactly those obtained from $\ST$ by deleting an arbitrary collection of edges contained in $T$.
In particular, if $s\le r$, then $|T|<r$ and every extremal $r$-graph is of the form $\ST$.
Moreover, for every extremal $r$-graph, the set $T$ is uniquely determined, since $T$ consists of all vertices of degree greater than $\delta_1(\ST)$.

We conclude this section with some notation.
Let $\mathcal F$ be a $k$-graph on $V$.
We define the \emph{density} of $\mathcal F$ to be $|\mathcal F|/\binom{|V|}{k}$.
For $U\subseteq V$, the $k$-graph \emph{induced} by $U$ is $\mathcal F[U]=\mathcal F\cap\binom Uk$.
The \emph{shadow} $\partial\mathcal F$ of $\mathcal F$ is the family of all $(k-1)$-sets contained in some edge of $\mathcal F$.
For $v\in V\setminus U$, the \emph{link} of $v$ in $\mathcal F$, restricted to $U$, consists of all $X\in\binom U{k-1}$ such that $X\cup\{v\}\in\mathcal F$.

\section{Vertex covers, shifted families, and disjoint subsets}\label{tools}

Throughout the proof of Theorem~\ref{main}, we write $H=\mathcal H$ and assume that $H$ is an $r$-graph on $V$ with $|V|=n>2rs$ and $\nu(H)<s$. We identify $V$ with $[n]$ whenever an ordering is needed. The definitions of a matching and the matching number extend to arbitrary families of sets. A \emph{vertex cover} of $H$ is a subset of $V$ meeting every edge. For each $v\in V$, let $b_v$ denote the number of non-edges containing $v$, and let
\[
 B=\binom{n-s}{r-1}\quad \text{and} \quad D=\binom{n-1}{r-1}-B.
\]
As usual, a binomial coefficient is zero if the lower index is negative or exceeds the upper index. Since $d_H(v)=\binom{n-1}{r-1}-b_v$, the inequality $\sigma_r(H)\ge rD$ is equivalent to
\begin{equation}\label{nonedge}
 \sum_{v\in F}b_v\le rB\quad\text{for every non-edge }F\text{ of }H.
\end{equation}

\begin{lemma}\label{lem:cover}
If $H$ satisfies \eqref{nonedge} and has a vertex cover $T$ of size $s-1$, then \eqref{eq:sharp} holds. Conversely, every family in \eqref{eq:sharp} has Ore-degree $rD$.
\end{lemma}

\begin{proof}
Since $T$ is a vertex cover of $H$, every $r$-subset of $V\setminus T$ is a non-edge. Each vertex in $V\setminus T$ belongs to exactly $B$ such non-edges and hence satisfies $b_v\ge B$. Thus \eqref{nonedge} forces $b_v=B$ for every $v\in V\setminus T$. It follows that every other non-edge is contained in $T$, which proves \eqref{eq:sharp}.

Conversely, suppose that \eqref{eq:sharp} holds. Then $b_v=B$ for $v\in V\setminus T$ and $b_v\le\binom{s-2}{r-1}<B$ for $v\in T$. Thus \eqref{nonedge} holds, with equality for every $r$-subset of $V\setminus T$, and hence the Ore-degree of $H$ is $rD$.
\end{proof}

In view of Lemma~\ref{lem:cover}, it suffices to show that every $H$ satisfying \eqref{nonedge} has a vertex cover of size $s-1$. For $s=2$ and $r\ge3$, this follows from Lemma~\ref{lem:BPR} below. For $r\le8$ and $s\ge\max\{3,r-2\}$, as well as for $r=s=2$, we may first add edges until the matching number is $s-1$. In Section~\ref{rows}, we find the desired cover by choosing one vertex from each edge of a maximum matching.

For the remaining values of $r$ and $s$, we first show in Section~\ref{deficit} that $H$ has nearly as many edges as $\ST$. In Section~\ref{sec:bounds}, we apply a sequence of shifts to $H$ and then undo them one at a time. At each step, we estimate the minimum number of edges left uncovered by an $(s-1)$-set. In Section~\ref{sec:proof}, we combine these estimates with \eqref{nonedge} to show that this minimum is zero for $H$.

The following results will be used in the proof.

\begin{lemma}[Balogh, Palmer, and Raeisi~\cite{BaloghPalmerRaeisi2026}]\label{lem:BPR}
Let $r\ge3$ and $n\ge2r+2$. If an $r$-graph on $n$ vertices is intersecting, then its Ore-degree is at most $r\binom{n-2}{r-2}$, with equality only for the family of all $r$-sets containing a fixed vertex.
\end{lemma}

\begin{lemma}[Frankl~\cite{Frankl2013}]\label{lem:Frankl}
Let $k\ge1$, $h\ge2$, and $m\ge(2h-1)k-h+1$. If a $k$-graph $\mathcal F$ on $m$ vertices has no matching of size $h$, then $|\mathcal F|\le\binom mk-\binom{m-h+1}k$.
\end{lemma}

\begin{lemma}[Erd\H os, Ko, and Rado~\cite{ErdosKR1961}]\label{lem:EKR}
An intersecting $k$-graph on $m\ge2k$ vertices has at most $\binom{m-1}{k-1}$ edges.
\end{lemma}

\begin{lemma}[K\H onig~\cite{LovaszPlummer1986}]\label{lem:Konig}
In a bipartite graph, the minimum size of a vertex cover is equal to the maximum size of a matching.
\end{lemma}

\begin{lemma}[Hall~\cite{Hall1935}]\label{lem:Hall}
A bipartite graph with parts $X$ and $Y$ has a matching covering $X$ if and only if every subset $A$ of $X$ has at least $|A|$ neighbors in $Y$.
\end{lemma}

\begin{lemma}[Tutte--Berge formula~\cite{LovaszPlummer1986}]\label{lem:TB}
For any graph $\Gamma$, its matching number is the minimum, over $A\subseteq V(\Gamma)$, of $|A|+\sum_F\lfloor |V(F)|/2\rfloor$, where $F$ ranges over the components of $\Gamma-A$.
\end{lemma}

Following Frankl and Kupavskii~\cite{FranklKupavskii2019}, we define the shifting operation on a family $\mathcal F$ of subsets of an ordered vertex set as follows. For $i<j$, we replace $j$ by $i$ in each member of $\mathcal F$ containing $j$ but not $i$, provided that the resulting set does not already belong to $\mathcal F$. This operation is called an $(i,j)$-shift. A family is said to be \emph{shifted} if it is fixed by every shift.

\begin{lemma}\label{lem:shift}
A shift preserves the number of members of each size and does not increase the matching number. If the family contains every $t$-superset of each of its $r$-sets, where $r<t$, then the shifted family has the same property.
\end{lemma}

\begin{proof}
We apply the same $(i,j)$-shift at all sizes. Since the replacements are distinct and new, the number of members of each size is unchanged.

A matching after the shift contains at most one new member, since all new members contain $i$. If there is such a member, we restore $j$ in place of $i$. If another member contains $j$, we replace its $j$ by $i$. This replacement already belonged to the original family, since the second member did not move. Thus the original family contains a matching of the same size.

For the last assertion, suppose first that an $r$-set has moved from $j$ to $i$. Each $t$-superset of the new member containing $j$ also contains the original member and hence is unchanged. For any other $t$-superset, replacing $i$ by $j$ produces a superset of the original member, so the given $t$-set is present after the shift.

Now suppose that the $r$-set is unchanged. If one of its $t$-supersets could move, its replacement would contain either the same $r$-set or the $r$-set obtained by replacing $j$ by $i$. In either case the replacement contains an $r$-set of the original family, since the given $r$-set did not move. Thus the replacement of the $t$-set is already present, a contradiction.
\end{proof}

Each nontrivial shift decreases the sum of the vertex labels over all members, so the process terminates. Note that for a shifted family on $[s+M]$, the links of $1,\ldots,s$ restricted to the last $M$ vertices are nested in decreasing order. We shall use this observation to compare the number of members disjoint from $[s-1]$ with the number of sets missing from these links.

\begin{lemma}\label{lem:links}
Let $\mathcal F$ be a shifted family on $[s+M]$ with no $s$ pairwise disjoint members, and let $1\le k\le M$. Denote by $\mathcal F_{k+1}$ the family of all members of $\mathcal F$ of size $k+1$. For $1\le i\le s$, let $L_i$ be the link of $i$ in $\mathcal F_{k+1}$ restricted to the last $M$ vertices. The missing density of a family is one minus its density. Let $\alpha$ be the density of $L_s$ and let $a$ be the sum of the missing densities of $L_1,\ldots,L_{s-1}$. In units of $\binom Mk$, let $e$ count the members of $\mathcal F_{k+1}$ disjoint from $[s-1]$, and let $d$ be the number of $(k+1)$-sets meeting $[s-1]$ minus $|\mathcal F_{k+1}|$. Then $\nu(L_s)<s$ and
\begin{equation}\label{initial}
 e\le K\alpha,\quad a\le d+e,\quad K=\frac{sk}{k+1}.
\end{equation}
Suppose further that $q\ge s-1$ and $qk\le M$. Choose $q$ pairwise disjoint $k$-sets uniformly at random from the last $M$ vertices and call them columns. Let $Z$ count the columns in $L_s$, and let $J$ count the pairs $(i,C)$ with $i<s$ and column $C\notin L_i$. Then there exists an integer $0\le u<s$ such that
\begin{equation}\label{column}
 Z\le u,\quad J\ge u(q-u)\ge Z(q-s+1),\quad \text{and} \quad a\ge(q-s+1)\alpha.
\end{equation}
\end{lemma}

\begin{proof}
Note that $d+e$ counts all missing $(k+1)$-sets meeting $[s-1]$, whereas $a$ counts only those meeting $[s]$ in a single vertex of $[s-1]$. This proves the second inequality in \eqref{initial}. Since $L_s\subseteq L_i$ for every $i$, we could extend any $s$ disjoint members of $L_s$ to $s$ disjoint members of $\mathcal F_{k+1}$ by adjoining distinct vertices of $[s]$. Hence $\nu(L_s)<s$.

To prove the first inequality in \eqref{initial}, observe that every $k$-subset of a member of $\mathcal F_{k+1}$ disjoint from $[s]$ belongs to $L_s$. Indeed, replacing the remaining vertex by $s$ yields another member of the shifted family. The following claim bounds the number of such members.

\begin{claim}\label{cl:complete}
For a shifted $k$-graph $L$ with $\nu(L)<s$, at most $(K-1)|L|$ sets of size $k+1$ have all their $k$-subsets in $L$.
\end{claim}

\begin{proof}
Call such a $(k+1)$-set complete in $L$. We proceed by induction on the number $v$ of vertices belonging to at least one edge of $L$, allowing $k$ to vary. The assertion is clear if $L$ is empty. If $v<ks$, then each edge extends to at most $v-k$ complete sets, since the additional vertex must also belong to an edge. As each complete set contains $k+1$ edges, the claim follows from $(v-k)/(k+1)\le K-1$. In particular, this settles the case $k=1$.

Now suppose that $v\ge ks$, so that $k\ge2$. Consider the deletion of the last vertex belonging to an edge and the link of this vertex. Both families are shifted, and clearly the first has matching number less than $s$. The same holds for the link. Indeed, $s$ disjoint edges in the link would leave at least $v-s(k-1)\ge s$ vertices unused. By shifting, these edges could be extended by distinct unused vertices to $s$ disjoint edges of $L$, a contradiction.

Complete sets avoiding the vertex remain complete in the deletion, while those containing it become complete $k$-sets in the link upon its removal. The two families have $|L|$ edges in total. Since the factor $sk/(k+1)-1$ decreases when $k$ is replaced by $k-1$, the claim follows by applying the induction hypothesis to both families.
\end{proof}

Applying Claim~\ref{cl:complete} to $L_s$ and adding the $|L_s|$ members containing $s$ and disjoint from $[s-1]$, we obtain the first inequality in \eqref{initial}.

We now prove \eqref{column}. Consider the links in the order $L_s,\ldots,L_1$. If the $i$th link contained at least $i$ columns for every $i$, then we could choose a previously unused column from each link in turn. Adjoining the corresponding vertices of $[s]$ would then yield $s$ disjoint members of $\mathcal F$, a contradiction. Hence, for some $0\le u<s$, the first $u+1$ links in this order together contain at most $u$ columns, since the links are nested. In particular, $Z\le u$, and each of these links other than $L_s$ misses at least $q-u$ columns. It follows that $J\ge u(q-u)\ge Z(q-s+1)$.

Let $\E$ denote expectation. Each column is a uniform $k$-set, so $\E J=qa$ and $\E Z=q\alpha$. Taking expectations in $J\ge Z(q-s+1)$, we obtain the last inequality in \eqref{column}.
\end{proof}

To strengthen \eqref{column}, we need a variance estimate for averages over pairwise disjoint sets. All averages below are taken with respect to the uniform distribution. For real functions $f$ and $h$ on the $b$-subsets of $[m]$, we write $\langle f,h\rangle=\E[f(F)h(F)]$ and $\|f\|^2=\langle f,f\rangle$, where $F$ is a uniformly chosen $b$-set. The indicator of an event $A$ is denoted by $\ind_A$. Let $\mathcal V_j$ be the span of $\ind_{I\subseteq F}$ for $|I|\le j$, with $\mathcal V_{-1}=\{0\}$. The $j$th component $f_j$ of $f$ is its orthogonal projection onto $\mathcal V_j\cap\mathcal V_{j-1}^{\perp}$. Since $\mathcal V_b$ contains all functions on the $b$-sets, $f=\sum_{j=0}^b f_j$ and $f_0=\E f$. By orthogonality, the variance of $f$ is $\Var f=\E[(f-\E f)^2]=\sum_{j\ge1}\|f_j\|^2$. We use $(x)_j=x(x-1)\cdots(x-j+1)$ and $(x)_0=1$.

\begin{lemma}[Filmus~\cite{Filmus2016}, Alev, Jeronimo, and Tulsiani~\cite{AlevJeronimoTulsiani2019}]\label{lem:average}
Let $1\le b\le t\le m-b$. For a function $f$ on the $b$-sets, let $p=\E f$ and $h_i=\E[f(F)\mid i\in F]$. Then
\begin{equation}\label{proj}
 f_1(F)=\frac{m-1}{m-b}\sum_{i\in F}(h_i-p)\quad \text{and} \quad
 \|f_1\|^2=\frac{b(m-1)}{m(m-b)}\sum_i(h_i-p)^2.
\end{equation}
Consider the operation of averaging a function over the $b$-subsets of a $t$-set and the reverse operation of averaging over the $t$-supersets of a $b$-set. Each operation maps the $j$th component to the $j$th component and multiplies its squared norm by
\begin{equation}\label{spec}
 L_j(b,t)=\frac{(b)_j(m-t)_j}{(t)_j(m-b)_j}\quad  \text{for } 0\le j\le b.
\end{equation}
The reverse operation maps all components of index greater than $b$ to zero. Moreover, averaging over the $b$-sets disjoint from a given $b$-set multiplies the $j$th component by $(-1)^j(b)_j/(m-b)_j$.
\end{lemma}

To see the normalization in \eqref{proj}, recall that $\sum_i h_i=mp$. Conditional on $i\in F$, each $j\ne i$ belongs to $F$ with probability $(b-1)/(m-1)$. It follows that the linear function on the right side of the first identity in \eqref{proj} has mean zero and conditional mean $h_i-p$ given $i\in F$. Consequently, subtracting this function from $f-p$ leaves a function orthogonal to every $\ind_{i\in F}$. This proves the first identity, and the second follows by taking the inner product of $f_1$ with $f$.

In \eqref{spec}, the size $m$ of the ground set will be clear from the context. Note that the factors in \eqref{spec} are nonincreasing in $j$. To see how these factors arise, we identify each $t$-set with its complement of size $m-t$. The average of $\ind_{I\subseteq F}$, $|I|=j$, is then $(b)_j/(t)_j$ times the indicator that $I$ misses this complement. In the reverse direction the corresponding factor is $(m-t)_j/(m-b)_j$. For a complement $A$, expanding $\prod_{i\in I}(1-\ind_{i\in A})$ shows that the term of degree $j$ is $(-1)^j\ind_{I\subseteq A}$. Thus the two signs cancel upon composition. Since the maps are adjoint with respect to the uniform measures and both preserve the spaces of functions of degree at most $j-1$, their composition has no terms of lower degree on the $j$th component. It follows that the product of the two factors is precisely the multiplier for the squared norm.

The following corollary of Lemma~\ref{lem:average} will be useful.

\begin{corollary}\label{cor:variance}
Let $F_1,\ldots,F_q$ be pairwise disjoint $b$-sets chosen uniformly at random from a set of $m\ge qb$ vertices, where $q\ge2$. For any two distinct indices $i$ and $j$, the covariance of $f(F_i)$ and $f(F_j)$ is at most $\Var f/(q-1)^2$. Moreover, the variance of the average of $f(F_1),\ldots,f(F_q)$ is at most $\Var f/(q-1)$.
\end{corollary}

\begin{proof}
The covariance in question is the inner product of $f-\E f$ with its average over disjoint $b$-sets. By Lemma~\ref{lem:average}, a nonconstant component can have a positive multiplier only if its index is even and at least two. Hence each such multiplier is at most $(b/(m-b))^2\le1/(q-1)^2$, which proves the first assertion. Summing the $q$ variances and the $q(q-1)$ covariances and dividing by $q^2$, we obtain the second assertion.
\end{proof}

\begin{lemma}\label{lem:quad}
Under the assumptions of Lemma~\ref{lem:links}, suppose further that $q\ge s$. Let $h=q-s+1$ and let $C=1$ for $q\ge2s-2$ and $C=q^2/[4(s-1)h]$ otherwise. For every $0\le z\le\alpha$,
\begin{equation}\label{quad}
 a\ge z(A-Ez),\quad A=q-Cq/(q-1),\quad  \text{and} \quad E=Cq(q-2)/(q-1).
\end{equation}
\end{lemma}

\begin{proof}
We choose $0\le c\le1$ such that $z=c\alpha$. By \eqref{column}, $cZ\le u\le s-1$. Since $u(q-u)$ is concave in $u$, its minimum on this interval is attained at an endpoint. If $q\ge2s-2$, then the function is increasing on this interval. Otherwise, $q(cZ)-C(cZ)^2$ is at most both $cZ(q-cZ)$ and $q^2/(4C)=(s-1)h$. In either case, it follows from \eqref{column} that $J\ge q(cZ)-C(cZ)^2$. Applying Corollary~\ref{cor:variance} to the indicator of $L_s$, we obtain $\Var(cZ/q)\le c^2\alpha(1-\alpha)/(q-1)\le z(1-z)/(q-1)$. Taking expectations in the bound on $J$ and using $\E(cZ)=qz$ and $\E J=qa$ yields $a\ge qz-Cq[z^2+z(1-z)/(q-1)]$, as desired.
\end{proof}

Finally, we recall the following result of Hoeffding.
\begin{lemma}[Hoeffding~\cite{Hoeffding1963}]\label{lem:Hoeffding}
Let $X$ be the sum of a sample of $b$ entries drawn uniformly without replacement from a list of $m\ge b$ real numbers, and let $Y$ be the sum of $b$ independent uniform draws from the same list. Then $\E F(X)\le\E F(Y)$ for every convex function $F\colon\mathbb R\to\mathbb R$.
\end{lemma}

\section{Finding a cover in a maximum matching for \texorpdfstring{$r\le8$}{r at most 8}}\label{rows}

\begin{lemma}\label{lem:rows}
Suppose that $2\le r\le8$ and $s\ge\max\{3,r-2\}$, or that $r=s=2$. Let $H$ be an $r$-graph on $n>2rs$ vertices satisfying $\nu(H)=s-1$ and \eqref{nonedge}. Then, for any maximum matching in $H$, we can choose one vertex from each edge of the matching so that the chosen vertices form a vertex cover of $H$.
\end{lemma}

\begin{proof}
We fix a maximum matching in $H$ and arrange its edges in $s-1$ rows of $r$ vertices each. Let $W$ be their union, $Y=V(H)\setminus W$, and $m=|Y|=n-r(s-1)\ge r(s+1)+1$. Observe that any $h$ rows together with $Y$ contain at most $h$ pairwise disjoint edges. Indeed, otherwise these edges and the remaining $s-1-h$ rows would form a matching of size at least $s$. In particular, $H[Y]$ is empty. Averaging \eqref{nonedge} over all members of $\binom Yr$, we obtain $\sum_{v\in Y}d_H(v)\ge mD$.

For the moment, we choose one vertex arbitrarily from each row and denote the set of these vertices by $C$. We compare the degree sums over $Y$ in $H$ and $\mathcal S_C$. In the latter family, each vertex of $Y$ has degree $D$. For $X\in\binom Wj$, $0\le j<r$, let $p_X$ be the probability that a uniform $(r-j)$-subset of $Y$ completes $X$ to an edge. Let $\Delta_j=\sum_{X\in\binom Wj}(p_X-\ind_{X\cap C\ne\varnothing})$. Clearly, $\Delta_0=0$. For convenience, let $\epsilon=r\bmod 2$, $b=r+\epsilon$, and $c_k=\binom{m-b-1}{r-1-k}$ for $1\le k<r$. Then
\begin{equation}\label{rowcount}
0\le\frac1m\sum_{v\in Y}d_H(v)-D
=\sum_{j=1}^{r-1}\binom{m-1}{r-1-j}\Delta_j
=\sum_{k=1}^{r-1}c_k\sum_{j=1}^k\binom b{k-j}\Delta_j.
\end{equation}
The first equality follows since each completion contributes $r-j$ to the degree sum and $(r-j)\binom m{r-j}/m=\binom{m-1}{r-1-j}$. For the second equality, we mark $b$ of the $m-1$ vertices and count the $(r-1-j)$-sets according to the number $k-j$ of marked vertices they contain.

To show that the right side of \eqref{rowcount} is nonpositive, we use a counting argument of Wei and Xu~\cite{WeiXu2026}. Using successive entries of a random permutation of $Y$, we assign disjoint blocks of prescribed lengths to the vertices of $W$ and, when needed, to some auxiliary vertices. For a subset $F$ of these vertices, let $X=F\cap W$. To test $F$, we take the first $r-|X|$ entries, in the order of the permutation, from the union of the blocks indexed by $F$ and adjoin them to $X$. The test succeeds if the resulting set is an edge of $H$. If the blocks contain enough entries, the selected entries form a uniform $(r-|X|)$-subset of $Y$, so the test succeeds with probability $p_X$. Note that successful tests on disjoint sets yield disjoint edges.

Let $L=\max\{1,\lceil r/2\rceil-1\}$. We first consider all the terms in \eqref{rowcount} with $k>L$.

\begin{claim}
$\displaystyle\sum_{k=L+1}^{r-1}c_k\sum_{j=1}^k\binom b{k-j}\Delta_j\le0$.
\end{claim}

\begin{proof}
The assertion is trivial for $r=2$, since the sum is empty. Suppose now that $r\ge3$. We adjoin $b$ auxiliary vertices to $W$ and assign blocks of length two to $r$ of them and blocks of length one to all other vertices. This requires $r(s+1)+\epsilon\le m$ entries. For each $L\le i\le r-2$, we test every $(i+1)$-set $F$. If $|F\cap W|=j$, then the corresponding blocks contain at least $2(i+1)-j-\epsilon\ge r-j$ entries, as required.

We now shift the family of all successful tests simultaneously at every size. By Lemma~\ref{lem:shift}, the resulting family still has no $s$ pairwise disjoint members. In Lemma~\ref{lem:links}, take $M=(r-1)s+\epsilon$ and denote the quantities $a,\alpha,K$ at size $i+1$ by $a_i,\alpha_i,K_i$, respectively. Let $F_i=a_i-K_i\alpha_i$ and $B_i=c_{i+1}\binom Mi$. The number of $(i+1)$-sets meeting $C$ is the same as the number meeting $[s-1]$, since $|C|=s-1$. By \eqref{initial}, the number of $(i+1)$-sets meeting $C$ minus the number of successful tests of size $i+1$ is at least $\binom Mi F_i$. On the other hand, each $X\in\binom Wj$ occurs in $\binom b{i+1-j}$ tests of size $i+1$. Thus the expected sum of these differences, weighted by $c_{i+1}$, is the negative of the sum in the claim. It therefore suffices to show that $\sum_i B_iF_i\ge0$ for every outcome.

Choose pairwise disjoint columns of prescribed sizes $i$ uniformly at random from the last $M$ vertices. Before sampling, we assign nonnegative weights to the columns with total weight one and with weight at most $1/Z_i$ on each column of size $i$, where $Z_i=s-1+K_i$. Let $w_i$ be the total weight at size $i$. For each vertex of $[s]$, consider the union of its links over the tested sizes. These unions are nested, since the same shifts were applied at every size. As in the proof of \eqref{column}, for some $0\le u<s$ the $u+1$ smallest links together contain at most $u$ columns. Let $w$ be the total weight of these columns. Each of these $u+1$ links other than the last misses columns of total weight at least $1-w$. For each column counted in $w$, its weight times $K_i+u$ is at most one, since $u\le s-1$. Hence the sum of the weights of these columns, each multiplied by the corresponding $K_i$, is at most $u-uw$. As these columns include all those in the last link, taking expectations yields $\sum_i w_i a_i\ge\sum_i w_i K_i\alpha_i$, or equivalently, $\sum_i w_iF_i\ge0$.

It remains to choose the sizes and weights of the columns. Before rounding, a total weight of one on columns of size $i$ requires $P_i=iZ_i$ vertices. To allow for rounding, we reduce the bound on the number of vertices by $r-11/4$ to $A=M-r+11/4$. Since $P_i=i(2s-1)-si/(i+1)$ increases with $i$, substituting $L$ and $L+1$ gives $P_L<A<P_i$ for $i>L$.

We claim that $\sum_i B_i(A-P_i)\ge0$. Let $u_L=1$ and define the remaining $u_j$ by the successive ratios in
\[
 \frac{B_{j+1}}{B_j}=\frac{M-j}{m-b-r+2+j}\frac{r-2-j}{j+1}
 \le\frac{r-1}r\frac{r-2-j}{j+1}=\frac{u_{j+1}}{u_j}.
\]
Indeed, in view of $m\ge r(s+1)+1$, it suffices to check that $(2r-1)(j-\epsilon)\ge(r-1)(r-3)$, which holds for $j\ge L$. Hence $B_i/B_L\le u_i$. Since $A-P_i<0$ for $i>L$, it suffices to verify that $\sum_i u_i(A-P_i)\ge0$. For $r=3,\ldots,8$ these sums are respectively $(2s+7)/4$, $(44s+1)/32$, $(20s+73)/60$, $(1100s-1125)/864$, $(3s+196)/980$, and $(40236s-127083)/40960$, all positive.

Since $L\lceil Z_L\rceil\le2Ls\le M$, columns of size $L$ alone suffice for a total weight of one. It follows that $F_L\ge0$. For each $i>L$, we now use columns of sizes $L$ and $i$. A weight of $v=(A-P_L)/(P_i-P_L)$ at size $i$ and the remaining weight at size $L$ would require exactly $A$ vertices before rounding. We choose $h=\lceil vZ_i\rceil$ columns of size $i$ and $\lceil(1-h/Z_i)Z_L\rceil$ columns of size $L$. The latter number is nonnegative, since $h<Z_i+1$ and $Z_L<Z_i$. Distribute weight $w_i=\min\{1,h/Z_i\}$ uniformly among the columns of size $i$ and the remaining weight uniformly among those of size $L$. Before rounding the number of columns of size $L$, the number of vertices required is
\[
 hi+(1-h/Z_i)LZ_L=A+(h-vZ_i)(i-LZ_L/Z_i)\le A+i-L+1/4\le M-L+1.
\]
Here we have used $L(1-Z_L/Z_i)=\frac{L}{L+1}\frac{i-L}{i+1}\frac{s}{Z_i}\le(3/4)(3/7)(3/4)<1/4$, since $L\le3$, $2\le i\le2L$, and $s\ge3$. Rounding adds fewer than $L$ vertices, so the total is at most $M$. As $w_iF_i+(1-w_i)F_L\ge0$, $w_i\ge v$ and $F_L\ge0$, we obtain $F_i\ge-(P_i-A)F_L/(A-P_L)$. Consequently, $\sum_i B_iF_i\ge F_L\sum_i B_i(A-P_i)/(A-P_L)\ge0$, as desired.
\end{proof}

We next test the singletons in each row separately using blocks of length $r-1$, which is possible since $m>r(r-1)$. At most one test in each row succeeds, and hence $\Delta_1\le0$. Suppose that equality holds. Then exactly one test in each row succeeds in every trial. To see that the successful vertex is independent of the trial, fix a vertex in the row and consider two completions differing in only one element. Since $m-r\ge(r-1)^2$, we may use the same blocks for the other $r-1$ vertices in both trials, avoiding the union of the two completions. Thus either both completions succeed or neither does. Any two completions are connected by a sequence of such changes, so in each row there is a vertex for which every completion succeeds.

If $r\le4$, the only term in \eqref{rowcount} outside the preceding claim is $c_1\Delta_1$, so the desired inequality follows. Suppose now that $5\le r\le8$. After discarding the nonpositive terms involving $\Delta_1$ and dividing by the coefficient of $\Delta_2$, it remains to show that $\Delta_2+\lambda\Delta_3\le0$. Here $\lambda=0$ for $r=5,6$, when only pairs need to be considered, and $\lambda=c_3/(c_2+bc_3)=(b+(m-b-r+3)/(r-3))^{-1}\le1/15$ for $r=7,8$. Accordingly, we count each pair with weight one and each triple with weight $\lambda$. In each trial, the excess is the total weight of successful tests minus the total weight of sets meeting $C$. By linearity of expectation, its mean is the corresponding contribution to $\Delta_2+\lambda\Delta_3$.

\begin{claim}
The contribution from subsets meeting at most two rows is nonpositive.
\end{claim}

\begin{proof}
We fix two rows $I,J$ and use blocks of length $u=\lceil(r-2)/2\rceil$ to test pairs and, for $r=7,8$, triples in their union. This is possible since $2ru\le m$. Within either row, two disjoint successful tests would yield two disjoint edges on that row together with $Y$. By Lemma~\ref{lem:EKR}, at most $r-1$ pairs and, for $r=7,8$, at most $\binom{r-1}2$ triples in the row can succeed. These bounds are precisely the numbers of pairs and triples in the row meeting $C$.

Among the successes meeting both rows, let $x$ count pairs and $y$ count triples, where $y=0$ if $\lambda=0$. Subtracting the corresponding counts for the sets meeting $C$, we obtain the excess
\[
 Z_{IJ}=x-(2r-1)+\lambda(y-S)\quad  \text{and} \quad  S=r^2(r-1)-2(r-1)\binom{r-1}2.
\]
For $r=7,8$, we form $\lfloor2r/3\rfloor$ disjoint triples with row sizes alternately $(2,1)$ and $(1,2)$. At most two of these triples can succeed. Permuting the two rows and their vertices uniformly at random makes each triple uniform among the $r^2(r-1)$ possibilities. It follows that $y\le2r^2(r-1)/\lfloor2r/3\rfloor\le S+33$.

Suppose that $Z_{IJ}>0$. Then $x\ge2r-3$, and in fact $x\ge2r$ if $\lambda=0$. Since the bipartite graph of successful pairs between $I$ and $J$ has matching number at most two, Lemma~\ref{lem:Konig} implies that two vertices cover all these pairs. Each of the two vertices has at least $x-r\ge4$ neighbors outside the cover, since the other meets at most $r$ pairs. Every successful test meeting both rows must meet this cover. Indeed, a test avoiding the cover uses at most two vertices of either row, leaving at least two choices of a neighbor for each cover vertex. The test could therefore be extended by two disjoint successful pairs, a contradiction. One cover vertex in each row would imply $Z_{IJ}\le0$. Thus we may assume that both vertices lie in $I$. It follows that $x\le2r$ and $y\le r^2(r-1)-r\binom{r-2}2-(r-2)\binom r2=S+r-2$ when triples are counted. Consequently, $Z_{IJ}\le7/5$.

Consider first the case $s<r$. If $Z_{IJ}>0$ and both cover vertices lie in $I$, the same argument shows that no pair within $J$ can succeed. We assign a fraction $1/(s-2)$ of the excess within each row to each of the other rows. The loss of at least $(r-1)/(s-2)\ge7/5$ from $J$ then compensates for $Z_{IJ}$. Taking expectations and summing over all pairs of rows, we count the contribution from each individual row exactly once.

Now suppose that $s\ge r$. Choose three rows and test the pairs and, for $r=7,8$, the triples meeting exactly two of them, using block lengths $u$, $u$, and $r-2-u$, respectively. This requires at most $r(r+1)$ entries. Since any two rows supply enough entries, the preceding bounds on $Z_{IJ}$ still hold. If all three excesses are nonpositive, the assertion follows. Otherwise, we may assume that $Z_{IJ}>0$ and both cover vertices lie in $I$. Two disjoint successful pairs between $J$ and the third row could then be extended by two further disjoint successful pairs between $I$ and $J$, a contradiction. Thus, by Lemma~\ref{lem:Konig}, at most $r$ pairs between $J$ and the third row succeed. It follows that the sum of the three excesses is at most $2(7/5)+1-r+33\lambda\le0$. Averaging over all choices of three rows counts each pair of rows equally often. This proves the claim.
\end{proof}

\begin{claim}
For $r=7,8$, the contribution from triples meeting three distinct rows is nonpositive.
\end{claim}

\begin{proof}
We choose four rows and test the triples meeting three distinct rows, using blocks of lengths $(1,1,2,2)$ for $r=7$ and $(1,2,2,2)$ for $r=8$. This requires at most $r(r-1)$ entries and supplies at least $r-3$ entries for each triple. By Lemma~\ref{lem:shift}, shifting the successful triples within rows preserves their number and does not increase the matching number on any collection of rows. Note that any three rows contain at most $3r^2$ successful triples. Indeed, a random partition of these rows into $r$ triples, each containing one vertex from each row, contains at most three successful triples. On three given rows, exactly $P=r^3-(r-1)^3$ triples with one vertex in each row meet $C$. If every choice of three rows yields at most $P$ successful triples, then there are at most $4P$ such triples in total. We may therefore assume that some three rows contain more than $P$ successful triples.

Starting with $j=3$, we delete, if possible, a vertex which forms a successful triple with the $(j+1)$st remaining vertex in each of the other two rows. After this deletion, the matching number on the three rows is at most $j-1$. Indeed, $j$ disjoint successful triples avoiding the deleted vertex would leave at least one of the first $j+1$ vertices unused in each of the other two rows. By shifting, these two unused vertices together with the deleted vertex would form another successful triple, a contradiction. The procedure continues with $j-1$ in place of $j$.

Suppose that the procedure stops at some $j>0$. Call the first $j$ remaining vertices of each row early and the others late. Every remaining successful triple contains at least two early vertices, since two late vertices could be shifted to position $j+1$ in their respective rows. As each deletion removes at most $r^2$ triples, the original number of successful triples is at most $(3-j)r^2+j^3+3j^2(r-j)\le P$, unless $(r,j)=(7,3)$. In this exceptional case, at least a quarter of the $27(r-3)$ triples with exactly two early vertices fail. To see this, take four disjoint triples on rows $I,J,K$ with early vertices in $IJ,IJ,IK,JK$, respectively. Permute the rows uniformly at random and, within each row, permute the early and late vertices separately. Each of the four triples is then uniform among the $27(r-3)$ candidates, and at least one of the four fails. Hence there are at most $27+3\cdot27=108<P$ successful triples, again a contradiction.

Thus all three deletions are possible, and the three deleted vertices cover all successful triples on these rows. Since one vertex from each row would cover only $P$ triples, we may label the rows $I,J,K$ so that they contain $3-h,h,0$ cover vertices, respectively, where $h=0,1$. Of the $3r^2-2hr$ triples meeting the cover, fewer than $3r-1-2hr$ fail.

We next show that the successful triples on the four rows avoiding this cover are pairwise intersecting. Suppose for a contradiction that two of them are disjoint. Avoiding the vertices of these two triples, we complete the three cover vertices to triples on $I,J,K$ by choosing distinct available partners uniformly at random from outside the cover in each row. This is possible since a row containing $i$ cover vertices has at least $r-i-2\ge3-i$ available partners. Each completion is uniform among at least $(r-2-2h)(r-2)>3r-1-2hr$ triples. Moreover, the three lists of possible completions are disjoint, since each triple contains exactly one cover vertex. Thus the sum of the three failure probabilities is at most the total number of failures divided by the size of the shortest list, and hence is less than one. Consequently, some choice yields three disjoint successful completions avoiding the two original triples. This contradicts the matching bound on the four rows.

If $h=0$, the three rows other than $I$ contain at most $r^2$ successful triples by the same disjoint sampling argument. Thus there are at most $r^2+3\cdot3r^2\le4P$ successful triples in total.

Suppose now that $h=1$, and let $R$ be the fourth row. Among the triples on $I,K,R$ or on $J,K,R$, at most $3r^2$ meet the cover. The remaining triples of these two types have one vertex in each of three parts of sizes $2r-3,r,r$, namely the uncovered vertices of $I\cup J$, the row $K$ and the row $R$. Among $r$ disjoint triples chosen uniformly at random across these parts, at most one succeeds, so there are at most $(2r-3)r$ such successful triples. Adding the bounds $3r^2-2r$ and $3r^2$ for $I,J,K$ and $I,J,R$, respectively, yields at most $4P$ successful triples in total. The claim follows by averaging over all choices of four rows, since each set of three rows occurs equally often.
\end{proof}

The three claims together with $\Delta_1\le0$ show that the right side of \eqref{rowcount} is nonpositive. Hence equality holds in \eqref{rowcount}, and in particular $\Delta_1=0$, since its coefficient is positive. By the equality case for singletons, we can now choose one vertex from each row for which every completion in $Y$ succeeds. These vertices form the desired cover. Indeed, an edge avoiding them and meeting $h$ rows leaves at least $m-r+h\ge h(r-1)$ vertices of $Y$ unused. Using these free vertices to complete the chosen vertices in the $h$ rows would yield $h+1$ disjoint edges on these rows together with $Y$, a contradiction.
\end{proof}

\section{Bounding the deficit by the variation of vertex degrees}\label{deficit}

\begin{lemma}\label{lem:deficit}
Let $s\ge3$, $r\ge\min\{9,s+3\}$, and $n>2rs$. Suppose that an $n$-vertex $r$-graph $H$ satisfies $\nu(H)<s$ and \eqref{nonedge}. For any $(s-1)$-subset $T$ of $V(H)$, let $d=(|\ST|-|H|)/B$. Then $0\le rd/(s-1)\le\gamma$, where
\[
 \gamma=\begin{cases}
 \min\{1,r/(2s+4)\} &\text{if }s\le9,\\
 2/5 &\text{if }s\ge10\text{ and }r\le22,\\
 1 &\text{otherwise}.
 \end{cases}
\]
\end{lemma}

\begin{proof}
Let $m=s-1$, $\zeta=rd/m$, $c=1-\zeta$, and $p_H=|H|/\binom nr$. We first relate $\zeta$ to the variation of the vertex degrees. Let $a=D/\binom{n-1}{r-1}$ and $f^H=\ind_H$. We claim that
\begin{equation}\label{global}
 p_H=a+(1-a)cm/n\quad \text{and} \quad
 \|f^H_1\|^2\le\frac{r(n-1)}{n-r}(p_H-a)(1-p_H).
\end{equation}
Indeed, the first identity follows from the fact that $H$ has $\binom{n-m}r+dB=(n-cm)B/r$ non-edges. On summing \eqref{nonedge} over all non-edges, we count $b_v$ once for each non-edge containing $v$. Hence $\sum_v b_v^2\le B\sum_v b_v$. For a vertex $v$ chosen uniformly at random, it follows that $b_v/\binom{n-1}{r-1}$ has mean $1-p_H$ and second moment at most $(1-a)(1-p_H)$. Its variance is therefore at most $(p_H-a)(1-p_H)$, and the inequality in \eqref{global} follows from \eqref{proj}.

By Lemma~\ref{lem:Frankl}, $\zeta\ge0$. On the other hand, \eqref{global} implies $p_H\ge a>0$ and hence $\zeta\le1$. We now suppose that $\zeta>\gamma$ and derive a contradiction. Then $\gamma<1$ and, in particular, $r\le22$. Our aim is to find a lower bound on $\|f^H_1\|^2$ incompatible with \eqref{global}. The argument uses two disjoint $r$-sets for $s=3,4$ and the edge density on a set of slightly more than $r$ vertices for $s\ge5$.

We begin with an identity common to both cases. For $1\le j\le n-m$, define
\[
 \Phi_j=\frac{(n-j)(n-m)}{jm(n-1)}
 \left(\frac{\binom nj}{\binom{n-m}j}-1\right)\quad \text{and} \quad
 Y=\frac{p_H(n-r)(n-cm)}{(1-p_H)rm(n-1)}.
\]
Since $1-p_H=(n-cm)\binom{n-m}r/[(n-m)\binom nr]$, \eqref{global} implies
\begin{equation}\label{def:normal}
 Y=\Phi_r-\zeta\frac{n-r}{r(n-1)}\quad  \text{and} \quad
 \frac{Y\|f^H_1\|^2}{p_H(1-p_H)}\le c.
\end{equation}
To expand $\Phi_j$ as a sum of positive terms, let $x^{\overline i}=x(x+1)\cdots(x+i-1)$, where the empty product is one. Then
\begin{equation}\label{def:expand}
 \Phi_j=1+\sum_{\ell=1}^{j-1}
 \frac{\binom{j-1}\ell}{\ell+1}\,
 \frac{n(m-1)^{\overline{\ell+1}}}{m(n-1)(n-s)_\ell}.
\end{equation}
To verify \eqref{def:expand}, we count multisets of size $j$ from $n-j$ objects according to the number $i$ of entries among $m-1$ distinguished objects, counting repetitions. There are $(m-1)^{\overline i}/i!$ choices for these entries and $\binom{n-m-i}{j-i}$ choices for the remaining entries. Summing over $i$ and dividing by $\binom{n-m}j$ yields $\binom{n-1}j/\binom{n-m}j=\sum_{i=0}^j\binom ji(m-1)^{\overline i}/(n-m)_i$. After substitution of $(n-j)\binom nj=n\binom{n-1}j$ in $\Phi_j$, the terms with $i=0,1$ together with the subtracted term contribute one. Writing $\ell=i-1$ in the remaining terms proves \eqref{def:expand}. In particular, it follows from \eqref{def:normal} that $Y\ge1-\zeta/r\ge c$.

\noindent\textbf{Case 1.} $s=3$ or $4$. We choose two disjoint $r$-sets uniformly at random. If the first is an edge, then the subgraph induced by the remaining $n-r$ vertices contains no matching of size $s-1$. Hence, by Lemma~\ref{lem:Frankl}, the conditional probability that the second is an edge is at most $\pi=1-\binom{n-r-s+2}r/\binom{n-r}r$. Let $\lambda=r/(n-r)\le1/(2s-1)$. By Lemma~\ref{lem:average}, the averaging operator over disjoint sets has eigenvalue $-\lambda$ on the first component and eigenvalues at least $-\lambda^3$ on all higher components. Comparing the resulting lower bound on the probability that both sets are edges with the upper bound $p_H\pi$, we obtain
\[
 p_H\pi\ge p_H^2-\lambda\|f^H_1\|^2-\lambda^3p_H(1-p_H).
\]
Let $J=(n-cm)/(n-1)$, $A=m(1-\pi)$, and $L=\pi/\lambda+\lambda^2$. We use the identity $p_H^2-p_H\pi=(1-\pi)p_H^2-\pi p_H(1-p_H)$ and multiply the preceding inequality by $Y/[\lambda p_H(1-p_H)]$. Since $p_H/(1-p_H)=m\lambda Y/J$, it follows from \eqref{def:normal} that
\[
 A(2Y-J)\le AY^2/J\le LY+c.
\]
The first inequality follows from $(Y-J)^2\ge0$.

Let $\beta=1/(2s+4)$. As $r\ge s+3$ in this case and $\zeta\ge r\beta$, it follows that $c\le1-(s+3)\beta$. By \eqref{def:normal} and the definition of $J$, both $Y$ and $J$ are affine functions of $c$. We claim that $A(2Y-J)\le LY+c$ still holds at the upper endpoint. Indeed, $\pi$ is the probability that a uniformly chosen $r$-set among the remaining vertices meets a fixed set of $m-1$ vertices. Considering the events of meeting each of these vertices separately yields $1\le \pi/\lambda\le m-1$. Thus $0<2A-L<2m-1$, and the slope of $LY+c-A(2Y-J)$ as a function of $c$ is at least $1-(2m-1)/r-m^2/(n-1)>0$.

For the rest of this case, we evaluate both sides at $c=1-(s+3)\beta$, so that $\zeta/r=(s+3)\beta/r\le\beta$. The inequality can be rewritten as $A(2Y-1)-LY\le c+A(J-1)$. The right side is $c+A(1-cm)/(n-1)$. For $s=3$, this is at most $21/50$, since $c=2/5$, $A\le2$, and $n-1\ge36$. For $s=4$, it is at most $5/12$, since $c=5/12$ and $cm>1$.

To estimate the left side, let $x=r/n$. In view of $\zeta/r\le\beta$, it suffices to retain the first two summands of \eqref{def:expand} with $j=r$ in \eqref{def:normal}. We use $n/(n-s)\ge1+s/n$ in the first summand and $(n-s)_2\le n^2$ in the second. Combining the quadratic terms by means of $3(r-1)+(r-1)(r-2)=r^2-1$, we obtain
\[
 Y\ge 1-\beta+\left(1-\frac1r\right)\left(\beta+\frac{m-1}{2}\right)x
 +\left(1-\frac1{r^2}\right)\frac{m^2-1}{6}x^2.
\]
To express these bounds in terms of $\lambda$, note that $x=\lambda/(1+\lambda)$. For $s=3$, the linear term is at least $x/2\ge2\lambda/5$ and $\pi=\lambda$. For $s=4$, the sum of the last two terms is at least $13x/14+64x^2/49\ge13\lambda/14$, since $\lambda-x=x^2(1+\lambda)$. Moreover, the probability of meeting both fixed vertices is $\lambda(r-1)/(n-r-1)\ge6\lambda^2/7$. It follows by inclusion and exclusion in the case $s=4$ that $Y\ge y$ and $\pi\le u$, where
\[
 (y,u)=
 \begin{cases}
 (1-\beta+2\lambda/5,\ \lambda) &\text{if }s=3,\\
 (1-\beta+13\lambda/14,\ 2\lambda-6\lambda^2/7)&\text{if }s=4.
 \end{cases}
\]
As $2A-L>0$ and $2y>1$, replacing $Y$ by $y$ and then $\pi$ by $u$ can only decrease $A(2Y-1)-LY$. It follows that
\[
 m(1-u)(2y-1)-(u/\lambda+\lambda^2)y\le
 \begin{cases}
 21/50&\text{if }s=3,\\
 5/12&\text{if }s=4.
 \end{cases}
\]
After cancellation, the left side is a cubic polynomial in $\lambda$. Its second derivative is $-5-12\lambda/5$ for $s=3$ and $-5363/294+1131\lambda/49$ for $s=4$. In either case the polynomial is concave on $[0,1/(2s-1)]$. At the two endpoints, the left side exceeds the right side by $7/25$ and $121/1250$ for $s=3$, and by $1/4$ and $184/50421$ for $s=4$, respectively. Hence the inequality fails throughout the interval, a contradiction.

\noindent\textbf{Case 2.} $s\ge5$. Let $t=r+k$, where $k=2$ for $s=5$, $k=3$ for $6\le s\le17$, and $k=4$ for $s\ge18$. To obtain a lower bound on the variance of the edge density on a random $t$-set, we first estimate the number of $t$-sets containing no edge.

\begin{claim}\label{cl:upper}
At most $\binom nt-\binom{n-m}t$ of the $t$-sets contain an edge of $H$.
\end{claim}

\begin{proof}
We apply the same sequence of shifts to the edges of $H$ and to all $t$-sets containing an edge of $H$. Before shifting, no $s$ members of the union of these two families are pairwise disjoint, since each contains an edge of $H$. By Lemma~\ref{lem:shift}, this remains true after shifting, and every $t$-set containing a shifted edge is still present. For $j=r,t$, denote the quantities $a$, $\alpha$, and $K$ of Lemma~\ref{lem:links} at size $j$ by $a_j$, $\alpha_j$, and $K_j$, respectively, so that $K_j=s(j-1)/j$. If a $(t-1)$-set is missing from one of the links, then all its $(r-1)$-subsets are missing from the corresponding link at size $r$. Averaging first over the $(r-1)$-subsets of a uniform $(t-1)$-set therefore yields $a_t\le a_r$.

For each $j=r,t$, we apply Lemma~\ref{lem:quad} with $q=\lfloor((2r-1)s+1)/(j-1)\rfloor$. This is possible since $n-s\ge(2r-1)s+1$. Let $h$, $C$, $A$, and $E$ be as in \eqref{quad}. Consider first $j=r$. In this case $q=2s+\lfloor(s+1)/(r-1)\rfloor$, so $A=E=q-q/(q-1)$. Recall that the deficit at size $r$ is at most $m/r$, since $\zeta\le1$. Thus \eqref{initial} and \eqref{column} imply
\[
 h\alpha_r\le a_r\le m/r+K_r\alpha_r\quad \text{and} \quad
 \alpha_r\le \alpha^*=\frac{m}{r(h-K_r)}\le\frac{m}{q+3},
\]
since $r(h-K_r)-q=(r-1)(q-2s+1)-s+1\ge3$ by the floor formula.

We next use the quadratic estimate to improve the bound on $\alpha_r$. For $F(z)=z[A(1-z)-K_r]-m/r$, \eqref{quad} implies $F(\alpha_r)\le0$. At the upper endpoint, $F(\alpha^*)=\alpha^*[A(1-\alpha^*)-h]>0$. Indeed, $10\le q\le2s+(s+1)/7$ and $A<q-1$, so $A(1-\alpha^*)-h=m-q/(q-1)-A\alpha^*>4m/(q+3)-10/9>0$. Let $\ell_0=1/6$ for $s=5,6$ and $\ell_0=1/8$ otherwise. To see that $F(\ell_0)>0$ as well, note that for fixed $A$ the expression $F(\ell_0)=\ell_0[A(1-\ell_0)-s]-(m-s\ell_0)/r$ increases with $r$. Substituting the least value of $r$ in each range and the indicated lower bound on $A$, we obtain the following estimates.
\[
\begin{array}{c|c|c}
 & A\ \text{at least}& F(\ell_0)\ \text{at least}\\ \hline
 s=5,6,\ r\ge8 & 2s-10/9 &(9s-38)/1296\\
 s\ge7,\ r\ge10 & 2s-13/12 &(24s-71)/3840\\
 s\ge7,\ r=9 & 2s+(s+1)/15-15/14 &(22s+7)/5760
\end{array}
\]
In the last row, $\lfloor(s+1)/8\rfloor\ge(s+1)/15$ since $s+1\ge8$. If $\ell_0\le\alpha_r\le\alpha^*$, then the concavity of $F$ would imply $F(\alpha_r)>0$, a contradiction. Hence $\alpha_r<\ell_0$. It follows that $a_t\le a_r\le m/r+K_r\ell_0\le R$, where $R=s/4$ for $s\le6$ and $R=(2s-1)/9$ otherwise.

We now consider $j=t$. Suppose for a contradiction that the claim fails. Then the deficit at size $t$ is negative, and hence $0<a_t<K_t\alpha_t$ by \eqref{initial} and \eqref{column}. Choose $0<y<1$ such that $yq\ge K_t$. Since $z=a_t/(yq)$ lies in $(0,\alpha_t]$, it follows from \eqref{quad} that $yq\ge A-Ez$. Solving for $z$ and using $R\ge yqz$, we obtain
\[
 \frac Rq\ge y\left(b-\frac{1-b}{q-2}\right)\quad \text{and} \quad b=\frac{1-y}{C}.
\]
The right side increases with $q$ and decreases with $C$. We choose $y$ as in the following table. Substituting the indicated bounds on $q$ and $C$ into the right side yields the lower bound in the last column, which exceeds the upper bound on $R/q$ in each case.
\[
\begin{array}{c|c|c|c|c|c}
 s& y& q\ge & C\le & R/q\le &\text{Lower bound}\\ \hline
 5&16/25&8&1&5/32&304/1875\\
 6&16/25&9&81/80&1/6&1328/7875\\
 7\le s\le17&27/40&(17s-9)/11\ge10&15/14&13/90&4671/32000\\
 s\ge18&27/40&\max\{17s/12-1,25\}&289/240&10/63&42741/265880
\end{array}
\]
For the bounds on $q$, we substitute the least possible $r$ in the formula for $q$ and use $\lfloor i/j\rfloor\ge(i-j+1)/j$ for positive integers $i,j$. For $q\le2m$, $C=w^2/(4w-4)$ decreases with $w=q/m$. In the last two rows, $w\ge35/22$ and $w\ge17/12$, respectively. It remains to check that $yq\ge K_t$. For the first three rows, this follows from $t\le18$ for $s\le6$ and $t\le25$ for $7\le s\le17$. In the last row, $q\ge2s-1-(7s-2)/(r+3)$, and hence
\[
 \frac q{K_t}\ge\left(2-\frac1s-\frac{7-2/s}{r+3}\right)\left(1+\frac1{r+3}\right)
 \ge\frac{481}{324}>\frac{40}{27},
\]
since the product increases with both $r$ and $s$ and takes the value $481/324$ at $(r,s)=(9,18)$. This completes the proof of the claim.
\end{proof}

We now return to the proof of the lemma. Let $X$ denote the edge density of $H$ on a uniformly chosen $t$-set. By Claim~\ref{cl:upper}, $\Pr(X=0)\ge P=\binom{n-m}t/\binom nt$. Applying the Cauchy--Schwarz inequality to $X$ and the indicator of the event $X>0$, we obtain $p_H^2=(\E X)^2\le(1-P)\E X^2$. On the other hand, the factors $L_j=L_j(r,t)$ in Lemma~\ref{lem:average} decrease with $j$ and $\sum_{j\ge1}\|f^H_j\|^2=p_H(1-p_H)$. Combining the resulting upper bound on $\Var X$ with the preceding lower bound yields
\[
 \frac{Pp_H^2}{1-P}\le\Var X\le L_2p_H(1-p_H)+(L_1-L_2)\|f^H_1\|^2.
\]
Let $x=r-1$, $y=t-1$, $\rho=k/y$, and $z=m/(n-m)$. Multiplying by $Y/[L_1p_H(1-p_H)]$, we see from the definitions of $Y$ and $\Phi_t$ that the left side becomes $Y^2/[(1+\zeta z)\Phi_t]$. By \eqref{def:normal}, the right side is at most $c+(L_2/L_1)(Y-c)$. Since $L_2/L_1\le x/y=1-\rho$ and $Y\ge c$, it follows that
\[
 \frac{Y^2}{(1+\zeta z)\Phi_t}\le(1-\rho)Y+\rho c.
\]
To compare the expansions of $\Phi_r$ and $\Phi_t$ term by term, we first derive an inequality which is linear in $Y$. Let $L=1-\rho/2$. Completing the square shows that the left side is at least $2LY-L^2(1+\zeta z)\Phi_t$. Since $2L-(1-\rho)=1$, it follows that $Y\le L^2(1+\zeta z)\Phi_t+\rho c$.

Let $u_\ell$ be the $\ell$th summand in \eqref{def:expand} for $j=t$. Then $\Phi_t=1+\sum_{\ell=1}^y u_\ell$ and $\Phi_r=1+\sum_{\ell=1}^y u_\ell\binom x\ell/\binom y\ell$. Substituting $Y\ge \Phi_r-\zeta/r$, $L^2=1-\rho+\rho^2/4$ and $c=1-\zeta$ into the preceding inequality and dividing by $\rho$, we obtain
\begin{equation}\label{def:tail}
 \zeta\left(1-\frac1{r\rho}\right)\le b\Phi_t+\sum_{\ell=1}^y c_\ell u_\ell,\quad
 b=\frac\rho4+\frac{\zeta zL^2}\rho,\quad \text{and} \quad
 c_\ell=\frac{1-\rho-\binom x\ell/\binom y\ell}\rho.
\end{equation}

To bound the two sums on the right side of \eqref{def:tail}, we estimate their first terms separately and compare the remaining terms with geometric series. Let $M=2r-1$. For $k=2,3,4$, we choose $(\omega,\zeta_0)=(1/5,4/7),(1/17,2/5),(0,2/5)$, respectively, so that $\omega\le1/s$ and $\zeta\ge\gamma\ge \zeta_0$. Let $e=1-\omega$ and $h=1-2\omega$. Then $Mz\le e$, and the ratio of $u_\ell$ to $\binom y\ell/[(\ell+1)M^\ell]$ is at most $h$ for $\ell=1,2$ and at most $e$ for $\ell=3$. Indeed, the inequalities $nM/(n-1)\le(n-s)/s$ and $Ms\le n-s-1$ in \eqref{def:expand} bound the ratio by $1-2/s$ for $\ell=1,2$ and by $(1-2/s)(1+1/s)/(1-1/(Ms))$ for $\ell=3$. The latter bound is at most one, and is at most $1-1/s$ when $s\le17$, since in this case $s-1\le2M$.

For $3\le\ell<y$, both factors in the following ratio decrease with $\ell$, so
\[
 \frac{u_{\ell+1}}{u_\ell}=\frac{y-\ell}{n-s-\ell}\frac{m+\ell}{\ell+2}
 \le\frac{r(s+2)}{5(Ms-3)}\le\frac16.
\]
To estimate the other sum, note that $c_1=0$ and the successive differences $c_{\ell+1}-c_\ell=y\binom x\ell/[(y-\ell)\binom y\ell]$ are nonincreasing, since consecutive nonzero differences have ratio $(x-\ell)/(y-\ell-1)$. For $\ell\ge2$, each difference is therefore at most the average $c_\ell/(\ell-1)$ of the preceding differences. It follows that $c_{\ell+1}/c_\ell\le\ell/(\ell-1)\le3/2$ for $\ell\ge3$. Thus the two sums starting at $\ell=3$ are at most $6u_3/5$ and $4c_3u_3/3$, respectively. Using $c_2=x/(y-1)$ and $c_3/c_2=(x+y-3)/(y-2)\le M/(y-2)$, we obtain
\[
 \Phi_t\le1+\frac yM\left(\frac h2+\frac{h(y-1)}{6M}+\frac{e(y-1)^2}{20M^2}\right),\qquad
 \sum c_\ell u_\ell\le\frac{xy}{M^2}\left(\frac h6+\frac e{18}\right).
\]
Since $Mz\le e$ and $2y=M+2k-1$,
\[
 \frac{b}{\zeta}\le\frac{k}{4y\zeta_0}+\frac{e(2y-k)^2}{4ykM}
 =\frac e{2k}+\frac{k/\zeta_0-e/k+e(k-1)^2/(kM)}{4y}.
\]
All three upper bounds decrease with $r$, since $2x=M-1$ and $4xy/M^2=1+(2k-2)/M-(2k-1)/M^2$. We now multiply \eqref{def:tail} by $\zeta_0/\zeta\le1$. The left side becomes $\zeta_0(k-1)(1-1/r)/k$, which increases with $r$. It therefore suffices to substitute the least possible $r$ in each of the three upper bounds and in the expression for the left side. The resulting estimates are listed below. Since $\zeta_0/\zeta\le1$, the product of the entries in the third and fourth columns plus the entry in the fifth column bounds the right side from above. The last two columns compare the two sides of the resulting inequality. All terminating decimals in the table represent exact fractions.
\[
\begin{array}{c|c|c|c|c|c|c}
 k&r\ge&\zeta_0 b/\zeta<&\Phi_t<&\sum c_\ell u_\ell<&
 \text{Right side}<&\text{Left side}\ge\\ \hline
 2&8&0.164&1.219&0.041&0.241&1/4\\
 3&9&0.129&1.352&0.061&0.236&32/135\\
 4&9&0.1324&1.444&0.074&0.266&4/15
\end{array}
\]
In each case, the upper bound on the right side is strictly smaller than the lower bound on the left side. This contradiction proves $\zeta\le\gamma$ and completes the proof of the lemma.
\end{proof}

\section{Uncovered edges and vertex degrees}\label{sec:bounds}

By Lemma~\ref{lem:cover}, it suffices to find an $(s-1)$-set $T$ meeting every edge of $H$. We first estimate the minimum number of edges disjoint from an $(s-1)$-set as we undo the shifts. When the deficit is small, this estimate and the Ore-degree condition suffice. For larger deficits, we shall also need bounds on the degrees of the vertices outside a minimizing set.

\subsection{Counting uncovered edges as we undo shifts}\label{sec:undo}

For the estimates below, let $r\ge3$, $s\ge2$, $n>2rs$, and $\nu(H)<s$. For the moment, we do not assume \eqref{nonedge}. As in Lemma~\ref{lem:deficit}, let $d=(|\ST|-|H|)/B$ for any $(s-1)$-set $T$. By Lemma~\ref{lem:shift}, we may apply a sequence of shifts to $H$ to obtain a shifted family without changing $d$. Starting with the shifted family, we undo the shifts one at a time until we recover $H$. Since the matching number did not increase at any step of the original sequence, every intermediate family $\mathcal K$ has matching number less than $s$. For each such $\mathcal K$, we choose an $(s-1)$-set $T$ minimizing the number of edges of $\mathcal K$ disjoint from $T$. We call $T$ a minimizing set. Let $U=V\setminus T$ and $G=\mathcal K[U]$, and denote by $\mathcal M$ the family of non-edges of $\mathcal K$ meeting $T$ in exactly one vertex. For the rest of this section and in Section~\ref{sec:proof}, we write
\[
 k=r-1,\quad N=|U|=n-s+1,\quad Q=\left\lfloor\frac{N-1}{k}\right\rfloor\ge2s,\quad \text{and} \quad \xi=1/Q,\quad \tau=1/r.
\]
We count edges and non-edges in units of $B=\binom{N-1}k$. Let $\phi=|G|/B$, $\psi=|\mathcal M|/B$, and, for $v\in U$, let $g_v=d_G(v)/B$ and $m_v=d_{\mathcal M}(v)/B$. Thus $g=\max_{v\in U}g_v$ is the largest normalized degree in $G$, and $p=r\phi/N$ is the density of $G$. Note that $(\phi+d)B$ is the number of non-edges of $\mathcal K$ meeting $T$, and hence $\psi\le\phi+d$. Our aim is to show that $\phi=0$ when $\mathcal K=H$.

To estimate the change in $\phi$ under a single shift, consider an arbitrary $s$-set $S$. Let $y=|\mathcal K[V\setminus S]|/B$. For the links of the vertices of $S$ restricted to $V\setminus S$, let $g^*$ denote their minimum density and $b_S$ the sum of their missing densities. Removing a vertex of minimum link density from $S$ leaves exactly $(y+g^*)B$ edges disjoint from the remaining $(s-1)$-set. By the choice of $T$, this number is at least $\phi B$. Of the non-edges counted by $b_S B$, exactly $(1-g^*)B$ contain the removed vertex. The others are among the $(y+g^*+d)B$ non-edges meeting the remaining $(s-1)$-set. It follows that
\begin{equation}\label{local}
 \phi\le y+g^*\quad \text{and} \quad b_S\le1+y+d.
\end{equation}
In particular, if $S=T\cup\{v\}$ for some $v\in U$, then removing $v$ leaves as few uncovered edges as possible by the choice of $T$. Moreover, the missing sets in the links of the other vertices of $S$ correspond to members of $\mathcal M$. Hence
\begin{equation}\label{adjoin}
 g^*=g_v\quad  \text{and} \quad b_S\le1-g_v+\psi.
\end{equation}

Suppose that $\phi$ increases when we undo an $(i,j)$-shift. Then the number of edges disjoint from the previous minimizing set must also increase. This is possible only if that set contains $i$ but not $j$. We adjoin $j$ to it to obtain an $s$-set $S$. Since every edge affected by the shift meets $S$, the value of $y$ is at most the previous value of $\phi$. Thus, by \eqref{local}, the increase in $\phi$ is at most $g^*$.

If $H$ satisfies \eqref{nonedge}, one further estimate holds at the final step $\mathcal K=H$. Indeed, each $v\in U$ belongs to $B(1-g_v)$ non-edges contained in $U$, so $b_v/B\ge1-g_v+m_v$. Thus \eqref{nonedge} implies $\sum_{v\in F}(g_v-m_v)\ge0$ for every non-edge $F\subseteq U$. Summing over all such $F$ and dividing by $B$, we have
\begin{equation}\label{orelocal}
 0\le\sum_{v\in U}(1-g_v)(g_v-m_v)\le r\phi-(1-g)k\psi,
\end{equation}
since $\sum_{v\in U}g_v=r\phi$ and $\sum_{v\in U}m_v=k\psi$. The remaining estimates in this subsection do not require the Ore-degree condition. The following lemma will be applied to families of links which admit no pairwise disjoint choices.

\begin{lemma}\label{lem:missing}
Let $\mathcal L_1,\ldots,\mathcal L_h$ be $k$-graphs on a common set of at least $qk$ vertices, where $q\ge2h$. If there are no pairwise disjoint choices $C_i\in\mathcal L_i$, then their missing densities $c_i$ satisfy
\[
 \sum_{i=1}^h c_i^2\ge 1-\frac{h}{4(q-1)^2}.
\]
\end{lemma}

\begin{proof}
We choose $q$ pairwise disjoint $k$-sets uniformly at random and form a bipartite graph by joining each $i$ to the chosen sets belonging to $\mathcal L_i$. By hypothesis, no matching covers all $h$ indices. Hence, by Lemma~\ref{lem:Hall}, some $j$ families together contain at most $j-1$ of the chosen sets.

We count ordered pairs of distinct chosen sets missing from the same family, once for each such family. Each of the $j$ families misses at least $q-j+1$ sets, so the count is at least $j(q-j+1)(q-j)\ge q(q-1)$. The last inequality holds since the difference is $(j-1)[(q-j)(q-j-1)-j]\ge0$ for $q\ge2j$. On the other hand, for any fixed ordered pair, the probability that both sets are missing from $\mathcal L_i$ is at most $c_i^2+1/[4(q-1)^2]$ by Corollary~\ref{cor:variance} and $c_i(1-c_i)\le1/4$. Taking expectations and dividing by $q(q-1)$ proves the lemma.
\end{proof}

\begin{lemma}\label{lem:small}
Let $\ell=1/(2s+4)$ and $\eta=(s-1)\ell$. If $d\le\min\{\eta,(s-1)/r\}$, then $\phi<\ell$ throughout the reversal of shifts. Moreover, at every step either $G$ is empty or $\psi>2\phi$.
\end{lemma}

\begin{proof}
We first show that $\phi<1/2$ for the shifted family. Let $\alpha$ be the density of the last link in Lemma~\ref{lem:links}. Since $T$ is a minimizing set, the number of edges disjoint from $T$ is at most the number disjoint from $[s-1]$. Thus \eqref{initial} and \eqref{column} with $q=2s$ imply $\phi\le s\alpha$ and $(1+s/r)\alpha\le d$. If $s\le3$, then
\[
 s\alpha\le\frac{sd}{1+sd/(s-1)}\le\frac{s(s-1)}{3s+4}<\frac12.
\]
We may therefore assume that $s\ge4$ and $\alpha>0$. Applying Lemma~\ref{lem:quad} with $q=2s$ and using $K<s$ in \eqref{initial}, we obtain
\[
 d>P(\alpha)\quad \text{and} \quad P(z)=z\left[\frac{4s(s-1)}{2s-1}(1-z)-s\right].
\]
The differences $P(1/(2s))-\eta$ and $P(\eta)-\eta$ equal $(s-4)/[2s(s+2)]$ and $(s-1)(3s^2-11s+2)/[2(s+2)^2(2s-1)]$, respectively. Both differences are nonnegative. Since $\alpha\le d\le\eta$, the concavity of $P$ implies $\alpha<1/(2s)$, as desired.

To control $\phi$ at the subsequent steps, we need the following claim.

\begin{claim}\label{cl:interval}
At any step with $\phi>0$ we have
\begin{equation}\label{eq:smallphi}
 1-\frac1{16(s-1)}\le\psi\left(1-\frac kN+\frac{k}{(N-r)\phi}\right).
\end{equation}
\end{claim}

\begin{proof}
Let $E$ be a uniformly chosen $r$-set in $U$, and let $A_E$ be the vector of missing densities of the links of the vertices of $T$ restricted to $U\setminus E$. By symmetry, a uniform $k$-subset of $U\setminus E$, averaged over $E$, is a uniform $k$-subset of $U$. Hence the entries of $A=\E A_E$ are the missing densities of the corresponding links on $U$. Here $\|\cdot\|$ denotes the Euclidean norm, so $\|A\|^2=\sum_i A_i^2$. Counting the members of $\mathcal M$ according to their unique vertex in $T$, we obtain $\sum_i A_i=|\mathcal M|/\binom Nk=(N-k)\psi/N$.

If $E\in G$, then pairwise disjoint choices from the links on $U\setminus E$ would yield a matching of size $s$ together with $E$. Since $N-r\ge(2s-1)k$, Lemma~\ref{lem:missing} with $q=2s-1$ implies $\|A_E\|^2\ge C=1-1/[16(s-1)]$.

Each coordinate of $A_E$ is the average of the indicator of the missing sets in a link over all $k$-subsets of $U\setminus E$. Let $t=L_1(k,N-r)/p$, where the ground set has size $N$. By Lemma~\ref{lem:average}, $\E\|A_E-A\|^2\le pt\sum_i A_i(1-A_i)$. As $\Pr(E\in G)=p$, there exists an edge $E$ for which $\|A_E-A\|^2\le t\sum_i A_i(1-A_i)$. For this edge, the triangle inequality and the Cauchy--Schwarz inequality yield
\[
 C\le\left(\|A\|+\sqrt{t\bigl(\textstyle\sum_i A_i-\|A\|^2\bigr)}\right)^2
 \le(1+t)\sum_i A_i .
\]
Substituting $t=kr/[(N-r)(N-k)p]$ and $p=r\phi/N$ proves \eqref{eq:smallphi}.
\end{proof}

We now show that $\phi$ cannot lie in $[\ell,1/2]$ at any step. Indeed, since $\psi\le\phi+\eta$, $r/N\le1/4$, and $N-r\ge(2s-1)k$, the right side of \eqref{eq:smallphi} is at most
\[
 F(\phi)=(\phi+\eta)\left(1+\frac{1/\phi-3/4}{2s-1}\right).
\]
Let $C=1-1/[16(s-1)]$. Note that $F(\ell)<F(1/2)<C$, since the successive differences are $(s+1)/[8(s+2)(2s-1)]$ and $(26s^2-65s+36)/[16(s-1)(s+2)(2s-1)]$, both positive for $s\ge2$. By convexity, $F(\phi)<C$ throughout $[\ell,1/2]$, contrary to \eqref{eq:smallphi}.

Since $\phi<1/2$ initially, it remains to rule out an increase from below $\ell$ to above $1/2$ in a single step. Suppose that such an increase occurs. Then $y<\ell$ for the $s$-set $S$ constructed before \eqref{orelocal}. It follows from \eqref{local} that $g^*>1/2-\ell$ and $b_S<1+\ell+\eta$. The $s$ links on $V\setminus S$ admit no pairwise disjoint choices, since these would yield a matching of size $s$. Applying Lemma~\ref{lem:missing} with $q=2s$ to their missing densities $c_i$, we obtain
\[
 \frac{17}{18}\le 1-\frac{s}{4(2s-1)^2}\le\sum_i c_i^2\le(1-g^*)b_S<\frac58\cdot\frac32,
\]
a contradiction. Thus $\phi<\ell$ at every step. Finally, if $\phi>0$ and $\psi\le2\phi$, then the right side of \eqref{eq:smallphi} is less than $2\ell+2/(2s-1)\le11/12$, whereas the left side is at least $15/16$. This proves the second assertion.
\end{proof}

\subsection{Degrees outside a minimizing set}\label{sec:estimates}

Throughout this subsection, we assume that $r\ge9$ and $Q\ge20$. Let $f=\ind_G$. For $p>0$, it follows from \eqref{proj} that $w=\|f_1\|^2/p$ measures the variation of the degrees in $G$ about their mean. We first derive a lower bound on $w$ in terms of the number of non-edges meeting $T$ in exactly one vertex. We then estimate the maximum degree of $G$ and use this estimate to bound $w$ from above.

\begin{lemma}\label{lem:required}
Suppose that $p>0$, and let $\theta>0$ satisfy $\theta\ge r\psi/N$. Writing $\mu=1-2\xi/3$, we have
\begin{equation}\label{gv}
 \frac p\theta\le 4(1-\tau)p+\mu w+\frac{1-p-w}{4}.
\end{equation}
\end{lemma}

\begin{proof}
We choose $Q$ pairwise disjoint $k$-sets $C_1,\ldots,C_Q$ in $U$ uniformly at random and construct an auxiliary graph $\Gamma$ as follows. The vertices of $\Gamma$ are the vertices of $T$, called rows, and the sets $C_i$, called columns. A row $x$ is adjacent to $C_i$ if and only if $\{x\}\cup C_i\in\mathcal K$. For $i\ne j$, let $e_{ij}$ be the density of $G[C_i\cup C_j]$ and join $C_i$ to $C_j$ if $e_{ij}>0$. There are no edges between rows. Each edge of $\Gamma$ represents an edge of $\mathcal K$ contained in the union of its endpoints, where a row is regarded as a singleton. Thus any matching in $\Gamma$ yields a matching of the same size in $\mathcal K$, and hence $\nu(\Gamma)\le s-1$.

\begin{claim}
Let $Z$ be the number of nonadjacent row--column pairs. Then there exist nonnegative weights $\lambda_i$ on the columns such that $\lambda_i+\lambda_j\ge2$ whenever $e_{ij}>0$ and $\sum_i\lambda_i^2\le4Z/Q$.
\end{claim}

\begin{proof}
Since $\nu(\Gamma)\le s-1$, Lemma~\ref{lem:TB} implies that there is a set $A\subseteq V(\Gamma)$ such that $\sum_F c_F\le b=s-1-|A|$, where $F$ ranges over the components of $\Gamma-A$ and $c_F=\lfloor |V(F)|/2\rfloor$. If $A$ contains $a$ columns, then $a+b$ rows remain in $\Gamma-A$. A component with $v_F$ columns contains at most $2c_F+1-v_F$ rows. Since a row and a column in distinct components are nonadjacent, it follows that
\[
 Z\ge(a+b)(Q-a)-\sum_F v_F(2c_F+1-v_F).
\]
Let $t=1-2a/Q$, which is nonnegative since $Q\ge2s$. We assign weight $1+t$ to the columns in $A$, $1-t$ to the isolated columns of $\Gamma-A$, and one to all other columns. As every neighbor of an isolated column of $\Gamma-A$ belongs to $A$, the weights satisfy the first assertion of the claim. Moreover, the sum of their squares is
\[
 a(1+t)^2+(Q-a)(1-t)^2+\sum_{c_F>0}v_Ft(2-t)
 =4a(1-a/Q)+\sum_{c_F>0}v_Ft(2-t).
\]
For a component with $c=c_F>0$, let $v=v_F$, $u=c/(c+1)$, and $z=v/c$. Since $2(c+1)\le2(s-a)\le Qt$, completing the square in $z$ yields
\[
 z\left[t(2-t)+\frac{4(2c+1-v)}Q\right]
 \le tz(4-t+2u-2uz)
 \le\frac{t(4-t+2u)^2}{8u}\le2(1+t).
\]
To verify the last inequality, note that $(4-t+2u)^2/u$ decreases for $1/2\le u\le1$, since its derivative is $4-(4-t)^2/u^2<0$. It therefore suffices to take $u=1/2$, in which case the inequality follows from $8(1+t)-t(5-t)^2=(1-t)^2(8-t)\ge0$. We multiply by $c$ and sum over all components with $c_F>0$. Since $2(1+t)=4(Q-a)/Q$ and $\sum_F c_F\le b$, comparison with the lower bound on $Z$ proves the claim.
\end{proof}

We now apply the claim. Let $e_i=\sum_{j\ne i}e_{ij}/(Q-1)$. Since $\lambda_i+\lambda_j\ge2$ whenever $e_{ij}>0$, each pair of columns contributes $2e_{ij}/(Q-1)$ to $\sum_i e_i$ and at least as much to $\sum_i\lambda_i e_i$. Moreover, $\E e_i=p$, since each $C_i\cup C_j$ is a uniformly chosen $2k$-subset of $U$. Applying the Cauchy--Schwarz inequality first to the sum over the columns and then to the expectation, we obtain
\[
 Q^2p^2\le\left(\E\sum_i\lambda_i e_i\right)^2
 \le \E\left[\sum_i\lambda_i^2\right]\E\left[\sum_i e_i^2\right]
 \le4\E Z\,\E e_1^2.
\]
Each member of $\mathcal M$ accounts for one missing pair precisely when its $k$ vertices in $U$ form a column. Thus $\E Z=Q|\mathcal M|/\binom Nk=Q(N-k)\psi/N$. Substituting this identity into the preceding inequality and using $N-k\le Qk$ and $\theta\ge r\psi/N$, we obtain
\begin{equation}\label{eq:columnmoment}
 p^2\le (4k/r)\theta\,(p^2+\Var e_1).
\end{equation}

To estimate $\Var e_1$, we first condition on $C_1$. Given $C_1$, the other $Q-1$ columns are uniformly chosen disjoint $k$-sets in $U\setminus C_1$, and $e_1$ is the average of the corresponding densities $e_{1j}$. By Corollary~\ref{cor:variance}, the conditional variance of $e_1$ is at most $\beta=1/(Q-2)$ times the conditional variance of $e_{12}$. Both conditional means are equal to $h=\E[e_{12}\mid C_1]$. To compute $h$, we first average $f$ over the $r$-subsets of a $2k$-set and then average the resulting function over all $2k$-sets containing $C_1$. It follows from the law of total variance and Lemma~\ref{lem:average} on $N$ vertices that
\[
 \Var e_1\le (1-\beta)\Var h+\beta\Var e_{12}
 =\sum_{j=1}^r L_j(r,2k)\big[(1-\beta)L_j(k,2k)+\beta\big]\|f_j\|^2.
\]
Here $L_j(k,2k)=0$ for $j>k$.

By \eqref{spec}, the coefficients in this sum are nonincreasing in $j$. It therefore suffices to bound the first two coefficients after multiplication by $4k/r$. Since $N\le(Q+1)k$, we have
\[
 \frac{N-2k}{N-r}\le\omega=\frac{1-\xi}{1-\xi/k}\quad \text{and} \quad
 \frac{N-2k}{N-k}\le1-\xi.
\]
Thus the first coefficient after multiplication by $4k/r$ is at most $\omega[(1-\beta)(1-\xi)+2\beta]=\omega(1+3\beta\xi)\le\mu$. Indeed, $\omega\le1-(1-1/k)\xi$ and $1-1/k-3\beta\ge2/3$, since $k\ge8$ and $\beta\le1/18$. For the second coefficient, let $\rho=1/(2k-1)$. Note that each of the two ratios above decreases when one is subtracted from its numerator and denominator. Since $2k/(2k-1)=1+\rho$ and $2(k-1)/(2k-1)=1-\rho$, it follows from \eqref{spec} that the second coefficient after multiplication by $4k/r$ is at most
\[
 \frac{\omega^2}4\left[(1-\beta)(1-\xi)^2(1-\rho^2)+4\beta(1+\rho)\right].
\]
We claim that the expression in brackets is at most $\omega^{-2}$. Since $\omega^{-1}=1+(1-1/k)\xi/(1-\xi)$ and $1/k\le2\rho$, we have $\omega^{-2}\ge1+(2-4\rho)\xi$. Subtracting the expression in brackets from this lower bound and dividing by $\xi$, we obtain
\[
 2+(2-\xi)(1-\beta)-3\beta/\xi-(4+4\beta/\xi)\rho
 +(1-\beta)(1-\xi)^2\rho^2/\xi .
\]
Each term is constant or decreasing in $\xi$, since $\beta/\xi=1/(1-2\xi)$. At $\xi=1/20$ the expression exceeds $(1-17\rho+34\rho^2)/2$. Since $k\ge8$, we have $0<\rho\le1/15$, and the latter quadratic is decreasing and positive on this interval. Thus, after multiplication by $4k/r$, every coefficient except the first is at most $1/4$. Finally, $\|f_1\|^2=pw$ and $\sum_{j\ge2}\|f_j\|^2=p(1-p-w)$, since $f$ is an indicator function. Substituting these bounds into \eqref{eq:columnmoment} and dividing by $\theta p$, we obtain \eqref{gv}.
\end{proof}

We next bound the minimum link density of an $s$-set $S$. Taking $S=T\cup\{v\}$ for a vertex $v$ of maximum degree in $G$ will then yield an upper bound on $g$.
\begin{lemma}\label{lem:smalllink}
Let $0<a<1/9$ and let $S$ be an $s$-subset of $V$. If $\xi b_S\le(1-a)\xi+2a/3$, then $g^*<a$. In particular, if $\xi\psi\le2a/3$, then $g<a$.
\end{lemma}

\begin{proof}
Suppose for a contradiction that $\xi b_S\le\Lambda=(1-a)\xi+2a/3$ and that every $x\in S$ has link density $p_x\ge a$ on $V\setminus S$. We choose $Q$ disjoint $k$-sets uniformly at random from $V\setminus S$ and let $Y_x$ be the proportion of these sets belonging to the link of $x$. Clearly, $\E Y_x=p_x$, and Corollary~\ref{cor:variance} implies $\Var Y_x\le\xi p_x(1-p_x)/(1-\xi)$.

To control the differences $p_x-Y_x$, we argue as follows. Let $u=(1-\xi)/2$, $X_x=\xi(1-p_x)+u(p_x-Y_x)$, and $b'_x=\xi(1-p_x)+up_x/2$. Then
\[
 \E X_x^2=\xi^2(1-p_x)^2+u^2\Var Y_x\le\xi(1-p_x)b'_x.
\]
Since $\sum_{x\in S}(1-p_x)=b_S$, some choice of columns satisfies $\sum_{x\in S} X_x^2/b'_x\le\Lambda$. We fix such a choice. The links cannot have distinct representatives among these columns, since such representatives would yield $s$ pairwise disjoint edges. By Lemma~\ref{lem:Hall}, some $j$ links together contain at most $j-1$ columns. Let $z=j\xi$. Then $\xi\le z\le1/2$ and $Y_x\le z-\xi$ for each of these $j$ links. Their average density is at least $a$ and at least $1-b_S/j\ge1-\Lambda/z$. Summing $X_x^2/b'_x\ge2X_x-b'_x$ over the corresponding $j$ vertices and multiplying by $\xi$, we obtain
\[
 \xi\Lambda\ge z\big[\xi+(3u/2-\xi)\max\{a,1-\Lambda/z\}-2u(z-\xi)\big].
\]
The two terms in the maximum are equal at $z_0=\Lambda/(1-a)\in(\xi,1/2)$. On each of the intervals $[\xi,z_0]$ and $[z_0,1/2]$, the right side is a concave quadratic in $z$. It therefore suffices to compare the two sides at $\xi$, $z_0$, and $1/2$. At these three points the right side minus $\xi\Lambda$ is, respectively,
\[
 a\xi(3u/2-2/3),\quad
 auz_0\left(\frac32-\frac4{3(1-a)}\right),\quad \text{and} \quad
 \frac u2\left[\frac32(1-2\Lambda)-(1-2\xi)\right].
\]
All three expressions are positive since $u\ge19/40$, $a<1/9$, and $\Lambda<1/8$. This contradiction proves $g^*<a$.

For the second assertion, suppose that $\xi\psi\le2a/3$ and choose $v\in U$ with $g_v=g$. If $g\ge a$, then \eqref{adjoin} applied to $S=T\cup\{v\}$ implies $\xi b_S\le\Lambda$ and $g^*=g_v\ge a$, contrary to the first assertion.
\end{proof}

The following lemma relates $w$ to $g$ and $p$.
\begin{lemma}\label{lem:allowed}
Suppose that $p>0$ and $R=(1-\xi)w>0$. Let $V_0=p/R$ and $L=(g-p)/R$. If $V_0\le1/4$, then
\begin{equation}\label{fv}
 R(5/4-V_0)^2\le 2V_0+(L+1/4)^2.
\end{equation}
\end{lemma}

\begin{proof}
Let $X=f_1/w$ on a uniformly chosen $r$-subset of $U$. Since $\E[fX]=\|f_1\|^2/w=p$, the conditional mean of $X$ given that the chosen set is an edge of $G$ is one. By \eqref{proj}, $X$ is the sum of $r$ weights sampled without replacement from the list
\[
 \frac{(N-1)(g_v-p)}{(N-r)w},\qquad v\in U.
\]
The weights have mean zero and lie in $[-V_0,L]$ since $(N-1)/(N-r)\le1/(1-\xi)$. To apply Lemma~\ref{lem:Hoeffding}, we choose $r$ independent weights $Y_1,\ldots,Y_r$ uniformly with replacement from the same list and let $Y=\sum_i Y_i$. It follows from \eqref{proj} that $\sigma^2=\E Y^2=r\E Y_1^2=p(N-1)/[w(N-r)]\le V_0$.

Consider the function $F(t)=\max\{0,t^2+t/4-\sigma^2\}^2$. It is convex, since it is the square of a nonnegative convex function. Applying Jensen's inequality to $X$ conditional on $f=1$, we obtain $pF(1)\le p\E[F(X)\mid f=1]\le\E F(X)$. Together with Lemma~\ref{lem:Hoeffding}, this yields
\[
 p(5/4-V_0)^2\le pF(1)\le\E F(X)\le\E F(Y)\le\Var(Y^2+Y/4),
\]
where the last inequality follows from $\E(Y^2+Y/4)=\sigma^2$. Since the $Y_i$ are independent and have mean zero, the terms $Y_i^2+Y_i/4$ and $2Y_iY_j$ for $i<j$ in the expansion of $Y^2+Y/4$ are pairwise uncorrelated. Moreover, $V_0\le1/4$ implies $0\le Y_i+1/4\le L+1/4$. Hence the sum of their variances is at most
\[
 \sigma^2(L+1/4)^2+4\binom r2(\sigma^2/r)^2
 \le V_0(L+1/4)^2+2V_0^2.
\]
Since $p/V_0=R$, dividing by $V_0$ proves \eqref{fv}.
\end{proof}

\section{Proof of Theorem~\ref{main}}\label{sec:proof}

We retain the notation of Section~\ref{sec:bounds}. We first use the degree estimates in Subsection~\ref{sec:estimates} to obtain a sufficient condition for a minimizing set $T$ to cover $\mathcal K$.

\begin{lemma}\label{lem:last}
Suppose that $r\ge9$ and $Q\ge20$. If $p\le1/24$ and $\psi\le5\phi/4$ at some step in the reversal of the shifts, then $T$ is a vertex cover of $\mathcal K$ at that step.
\end{lemma}

\begin{proof}
Suppose for a contradiction that $T$ does not cover $\mathcal K$. Then $p>0$. Since $r\psi/N\le5p/4$, we may apply Lemma~\ref{lem:required} with $\theta=5p/4$. As $\mu\le1$, we obtain $4/5\le1/4+15p/4+3w/4$. Hence $w\ge11/15-5p\ge21/40$, and so $R=(1-\xi)w\ge(19/20)(21/40)>9/20$. On the other hand, $\xi N\le k(1+\xi)$ implies $\xi\psi\le(1+\xi)5p/4<1/15$. Applying Lemma~\ref{lem:smalllink} with $a=1/10$, we obtain $g<1/10$. Thus $V_0=p/R<1/10$ and $0\le L=(g-p)/R<1/4$. By Lemma~\ref{lem:allowed},
\[
 \frac12<\frac9{20}\left(\frac{23}{20}\right)^2
 < R(5/4-V_0)^2\le 2V_0+(L+1/4)^2
 <\frac15+\frac14<\frac12,
\]
a contradiction.
\end{proof}

To apply Lemma~\ref{lem:last}, it remains to show that $p$ stays small as we undo the shifts. We begin with the shifted family. Let $\alpha$ be the density of its last link. By Lemma~\ref{lem:links}, this link has matching number less than $s$. Since $n-s\ge(2s-1)k-s+1$, it follows from Lemma~\ref{lem:Frankl} that
\[
 1-\alpha\ge\frac{\binom{n-2s+1}k}{\binom{n-s}k}
 \ge\exp\left(-\frac{k(s-1)}{n-2s-r+3}\right)>3/5 .
\]
The second inequality follows by applying $\log(1-x)\ge-x/(1-x)$ to each factor, and the last one follows from $n-2s-r+3>2k(s-1)$. For $Q\ge20$, Lemmas~\ref{lem:links} and~\ref{lem:quad} with $q=Q$ imply
\begin{equation}\label{initialp}
 p\le\frac{ks\alpha}{N}<\frac{\alpha}{2}\ \text{ if }\alpha>0\qquad \text{and} \qquad
 \alpha\left[\frac{18}{19}(1-\alpha)-\frac12\right]\le\xi d.
\end{equation}
Indeed, $\phi\le sk\alpha/r$, and $Q(Q-2)\alpha(1-\alpha)/(Q-1)\le d+sk\alpha/r$. The first bound in \eqref{initialp} follows from $p=r\phi/N$. For the second, divide the latter inequality by $Q$ and use $s/Q\le1/2$ and $(Q-2)/(Q-1)\ge18/19$. Note also that $p=0$ if $\alpha=0$.

\begin{lemma}\label{lem:large}
Suppose that $s\ge10$, $9\le r\le2s+3$, and $0\le rd/(s-1)\le\gamma$, where $\gamma$ is as in Lemma~\ref{lem:deficit}. Then $p\le1/24$ throughout the reversal of shifts, and $\xi\psi\le1/15$ at every step.
\end{lemma}

\begin{proof}
By assumption, $Q\ge2s\ge20$ and $\xi d\le\gamma/(2r)\le1/45$. The quadratic in \eqref{initialp} is concave and exceeds $1/45$ at both $1/12$ and $2/5$. Since $\alpha<2/5$, it follows that $\alpha<1/12$ and hence $p<1/24$ initially.

Let $P=1/24$, $P'=P+\xi/8$, and $\delta=\gamma\tau(1-2\xi)/(2-\tau)$. Note that $rd/N\le\delta$. Indeed, $(2r-1)(s-1)\le N-2r-1$ and $2N\le2k(Q+1)\le(2r+1)Q$, where the last inequality follows from $2k\le3Q$. Recalling that $\psi\le\phi+d$ and $p=r\phi/N$, we obtain
\begin{equation}\label{eq:psi}
 r\psi/N\le p+\delta\quad \text{and} \quad \xi\psi\le(1-\tau)(1+\xi)(p+\delta).
\end{equation}

Suppose for a contradiction that $p$ exceeds $P$ at some step, and consider the first such step. We shall show that the new value of $p$ is less than $P'$ and then use the two estimates on the variation of the degrees to exclude the entire interval $[P,P']$. For this purpose, we need the following claim.

\begin{claim}\label{cl:bounds}
For $P\le x\le P'$, let $a_x=x+1/20+\xi/8$ and $R_0=1/3+\xi/2$. With $\mu=1-2\xi/3$, we have
\begin{align}
 (1-\tau)(1+\xi)(x+\delta)&\le2a_x/3,\label{eq:test1}\\
 \frac{x}{x+\delta}&>4(1-\tau)x+\frac{1-x}4+
 \left(\mu-\frac14\right)\frac{R_0}{1-\xi}.\label{eq:test2}
\end{align}
\end{claim}

\begin{proof}
For fixed $\gamma$, it suffices to prove both inequalities for the largest possible value of $\tau$. To see this, note that
\[
 x+\delta\le P'+(2/85)(1-2\xi)\le1/14\quad \text{and} \quad
 \frac{\partial\delta}{\partial\tau}=\frac{2\gamma(1-2\xi)}{(2-\tau)^2}\ge9/50 .
\]
Thus $(1-\tau)(x+\delta)$ increases with $\tau$, whereas the derivative of $x/(x+\delta)$ with respect to $\tau$ is less than $-4x$. Consequently, we need only consider $(\gamma,\tau)=(2/5,1/9)$ and $(1,1/23)$. Let $b=\gamma\tau/(2-\tau)$, so $b=2/85$ or $1/45$ and $\delta=b(1-2\xi)$.

In \eqref{eq:test1}, the left side increases faster with $x$ than the right side. It therefore suffices to take $x=P'$, in which case the left side is at most
\[
 (1-\tau)(P+b)+\xi/6\le11/180+\xi/6=2a_{P'}/3,
\]
since $(1+\xi)(P'+\delta)=P+b+\xi[1/6-b+\xi(1/8-2b)]$ and $\xi/8<b$. For \eqref{eq:test2}, note that $\delta\ge1/50$ and hence $\delta/(x+\delta)^2>15/4$. Thus the left side again increases faster with $x$, and this time it suffices to take $x=P$. At this point the left side is at least $P/(P+b)+2Pb\xi/(P+b)^2$, since $1/(1-z)\ge1+z$ for $0\le z<1$. The right side is equal to
\[
 \frac12+\left(\frac{15}4-4\tau\right)P+
 \xi\left(\frac13+\frac5{72(1-\xi)}\right).
\]
For the two choices of $b$, the constant terms in the lower bound on the left side are $85/133$ and $15/23$, respectively. Each exceeds the corresponding constant term on the right side. Since $2Pb/(P+b)^2>4/9>1/3+5/[72(1-\xi)]$, the claim follows.
\end{proof}

We now consider the first step at which $p>P$ and choose $S$ as in Subsection~\ref{sec:undo}, so that $ry/N\le P$. Let $a=a_{P'}\le5/48<(1-\tau)/8$. By \eqref{local} and \eqref{eq:test1} at $x=P'$,
\[
 \xi b_S\le \xi+(1-\tau)(1+\xi)(P+\delta)
 \le \xi+2a/3-(1-\tau)(1+\xi)\xi/8\le(1-a)\xi+2a/3.
\]
Hence $g^*<a$ by Lemma~\ref{lem:smalllink}. Since $r/N\le\xi/(1-\tau)$, it follows from \eqref{local} that $p\le r(y+g^*)/N<P'$.

Since $P<p<P'$, Claim~\ref{cl:bounds} now applies with $x=p$. Let $a=a_p$. It follows from \eqref{eq:psi} and \eqref{eq:test1} that $\xi\psi\le2a/3$, and hence $g<a$ by Lemma~\ref{lem:smalllink}. Moreover, $r\psi/N\le p+\delta$ by \eqref{eq:psi}, so Lemma~\ref{lem:required} applies with $\theta=p+\delta$. Comparing \eqref{gv} with \eqref{eq:test2} at $x=p$, we obtain $R=(1-\xi)w>R_0$. Consequently, the parameters in Lemma~\ref{lem:allowed} satisfy
\[
 V_0\le P'/R_0\le1/8+3\xi/16\quad  \text{and} \quad
 L\le(a-p)/R_0\le3/20+3\xi/20.
\]
In particular, $V_0<1/4$, so \eqref{fv} holds. The right side of \eqref{fv} is at most $1/4+3\xi/8+(2/5+3\xi/20)^2\le41/100+\xi/2$. On the other hand, the left side is at least
\[
 R_0(5/4-P'/R_0)^2\ge\frac98(11R_0/8-2P')=\frac{27}{64}+\frac{63\xi}{128},
\]
where the inequality follows by dropping the nonnegative term $R_0(1/8-P'/R_0)^2$. Since $\xi\le1/20$, this lower bound exceeds $41/100+\xi/2$, a contradiction. Thus $p\le P$ at every step. Finally, \eqref{eq:psi} and \eqref{eq:test1} at $x=P$ imply $\xi\psi\le2a_P/3\le1/15$.
\end{proof}

\begin{proof}[\textnormal{\textbf{Proof of Theorem~\ref{main}}}]
Suppose that $\nu(H)<s$ and $\sigma_r(H)\ge rD$. In view of Lemma~\ref{lem:cover}, it suffices to find a vertex cover of size $s-1$. For $s=2$ and $r\ge3$, this follows from Lemma~\ref{lem:BPR}, since $D=\binom{n-2}{r-2}$.

Suppose first that $r=s=2$ or that $2\le r\le8$ and $s\ge\max\{3,r-2\}$. We may add edges to $H$ until the matching number is $s-1$. Indeed, adding an edge increases the matching number by at most one and preserves \eqref{nonedge}, since none of the $b_v$ increases. By Lemma~\ref{lem:rows}, the enlarged family has a vertex cover of size $s-1$, which is also a vertex cover of $H$.

We may now assume that $s\ge3$ and $r\ge\min\{9,s+3\}$. By Lemma~\ref{lem:deficit}, $0\le d\le\gamma(s-1)/r$. We choose a minimizing set $T$ for $H$ and suppose for a contradiction that $G=H[V\setminus T]$ is nonempty.

If $d\le(s-1)/(2s+4)$, then Lemma~\ref{lem:small} implies $\phi<1/(2s+4)$ and $\psi>2\phi$. On the other hand, since $g\le\phi<1/8$, it follows from \eqref{orelocal} that $\psi\le r\phi/[(1-g)(r-1)]<2\phi$, a contradiction.

It remains to consider $d>(s-1)/(2s+4)$. By the definition of $\gamma$, we have $s\ge10$ and $9\le r\le2s+3$, so $Q\ge2s\ge20$. By Lemma~\ref{lem:large}, $p\le1/24$ and $\xi\psi\le1/15$. Applying Lemma~\ref{lem:smalllink} with $a=1/10$, we obtain $g<1/10$. Since $r\ge9$, \eqref{orelocal} now implies $\psi\le5\phi/4$. Thus Lemma~\ref{lem:last} implies that $T$ covers $H$, again a contradiction. This completes the proof of Theorem~\ref{main}.
\end{proof}

\section*{AI Declaration}
At the beginning of this project, the authors had proved Theorem~\ref{main} in the range of $r\ge 3s+9$ or $n\ge cs$, where $c$ is an absolute constant, through discussions with ChatGPT (GPT-6).
After the release of ChatGPT (GPT-6.3), the authors then asked AI tools to work on the theorem directly based on our previous results, to see whether the result could be generalized to all cases.
The initial attempts mainly consisted of trying to optimize methods from previous work and did not lead to the result.
After the authors provided the previous strategy, the AI tools quickly produced an argument yielding the theorem.
In addition, the authors used AI to assist in checking proofs and improving exposition.

\end{document}